\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{stdink}{HTML}{006BA4}
\definecolor{stdfill}{HTML}{DCEBF5}
\definecolor{pairink}{HTML}{5B3A82}
\definecolor{pairfill}{HTML}{EEE7F5}
\definecolor{revink}{HTML}{D55E00}
\definecolor{revfill}{HTML}{FBECE2}
\definecolor{midgray}{HTML}{6E757C}

\newcommand{\papertitle}{Permutation-Sector Spectral Gaps in Quantum Lattice Systems}
\newcommand{\pdfpapertitle}{Permutation-Sector Spectral Gaps in Quantum Lattice Systems}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 28, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Structure-factor gap bounds, limits of twist-curvature bounds, translation-invariant counterexamples, and sector-ordering reversal in permutation sectors of quantum lattice systems},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.32\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}
\AddToHook{cmd/subsection/before}{\par\Needspace{7\baselineskip}}
\AddToHook{cmd/paragraph/before}{\par\Needspace{4\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{permthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{permrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{permthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{permrem}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proof/before}{\par\Needspace{4\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.38\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{4.0mm}%
    \setlength{\rightmargin}{4.0mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.03}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.26\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\half}{\tfrac{1}{2}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1, #2\rangle}

\newcommand{\Ddisp}{D_{\mathrm{disp}}}
\newcommand{\Pst}{P_{\mathrm{Stab}(i)}}
\newcommand{\PB}{P_{\mathrm{B}}}
\newcommand{\Dst}{\Delta_{\mathrm{st}}}
\newcommand{\Dns}{\Delta_{\mathrm{ns}}}
\newcommand{\pd}{p_{\mathrm{d}}}
\newcommand{\pbare}{p_{\mathrm{bare}}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{13.4pt}{17.8pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
When a quantum lattice Hamiltonian is invariant under particle-label permutations \(S_N\) (\(N > 1\)), the totally symmetric bosonic sector hosts the ground state under broad positivity conditions, while spin-wave, impurity, and multicomponent excitations can live in non-symmetric representations. Two basic questions arise: how tightly do ground-state responses bound the standard-sector (\([N-1,1]\)) gap \(\Dst\), and is the lowest non-symmetric gap \(\Dns\) always attained in \([N-1,1]\)? For nearest-neighbor hopping along \(x\), using Reynolds projection and opposite-momentum boosts \(\pm q\), we derive an exact \(f\)-sum identity yielding the variational bound \(\Dns \le \Dst \le \frac{N-1}{N-S(q)}(1-\cos q)\kappa_x\), where \(S(q) < N\) is the static structure factor and \(\kappa_x\) is minus the hopping energy per particle along \(x\). On an \(L\)-site periodic ring at \(q = 2\pi/L\), this bound holds for real nearest-neighbor hopping coupled to any occupation-dependent Hermitian bath without ground-state simplicity, reality, or finite bath dimension, and extends at fixed Hamiltonian to nets of approximate symmetric ground states; a real \(18\)-state two-particle model illustrates the need for both directions by exhibiting orthogonal symmetric ground states whose opposite-momentum boost energies split strictly under degeneracy. By contrast, adiabatic flux twists behave very differently once bosonic states are projected out: on any finite connected configuration graph with a real diagonal potential, positive individual transition rates, and permutation-covariant single-particle twists, the ground-state curvature \(a = E''(0)\) under a single-particle flux twist (in flux per unit length \(A\)) yields a bound on \(\Dst\) weighted by the standard-sector projection weight \(\pd\) of the dressed twist state, \(\pd \Dst \le k_L^2 a/2\) (\(k_L = 2\pi/L\)), separating it from unweighted two-color winding bounds (which admit symmetric states and can fail if only summed rates of parallel transitions are positive), with \(\sqrt{\pd}\) bounded below via the Fubini--Study metric \(g_{AA}\). Differentiating at fixed finite volume before taking large-system limits, we show that \(\pd\) can collapse completely and rule out any universal bound \(\Dst \le B k_L^2 a/2 + o(L^{-2})\). In a ring of \(N\) contiguous particles with a mobile vacancy or a moving break in the exchange bonds, the entire ground-state twist branch (\(\abs{A} < k_L/2\)), curvature, metric, and structure factor remain unchanged while \(\Dst/(k_L^2 a/2)\) varies freely, so ground-state geometry alone cannot decide asymptotic curvature bounds or eventual boundedness of the gap-to-curvature ratio; both a movable local obstacle with fixed rates at arbitrary positive density and a ring of \(N = L \ge 122\) particles with no auxiliary degrees of freedom and a size-dependent purely occupation-dependent potential likewise drive \(a \to 0\) while maintaining \(\liminf L^2 \Dns \ge \pi^2 t\), where \(t\) is the particle hopping amplitude (set to unity in the latter ring). On the second question, the \([N-1,1]\) ordering familiar from open chains with nearest-neighbor hopping can fail on periodic rings: at unit occupancy (\(N \ge 4\)), tuning cyclic exchange against uniform all-pair exchange drives an exact crossing from \([N-1,1]\) into \([N-2,2]\) strictly below the minimum energy of every other nontrivial sector, and on the four-particle five-site repulsive Bose--Hubbard ring (with ordinary unit hopping alone) strong on-site repulsion (\(U = 1000\)) reverses the lowest non-symmetric sector from \([3,1]\) at \(U = 0\) to the three-row spatial sector \([2,1,1]\) strictly above the unique symmetric ground-state energy. The main theorems (formalized as \(59\) statements) have been mechanically verified in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Permutation sectors beyond the bosonic ground state}\label{subsec:motivation}

When \(N\) indistinguishable quantum particles move on a lattice under a spin-independent Hamiltonian, the particle-permutation group \(S_N\) commutes with the dynamics, decomposing the full Hilbert space into orthogonal isotypic sectors labeled by Young diagrams \(\lambda \vdash N\)~\cite{Sagan2001}. In multicomponent bosonic gases, spinor condensates~\cite{StamperKurn2013}, and alkaline-earth \(\mathrm{SU}(M)\) lattice systems~\cite{Cazalilla2014}, the totally symmetric spatial representation \([N]\) corresponds to totally symmetric internal states for bosons (maximally polarized for spin-\(1/2\), and spanning multiple total-spin values for higher spin~\cite{Eisenberg2002,Suto1993,KatsuraTasaki2013,Tasaki2020}) and to totally antisymmetric internal states for fermions (realizable when \(M \ge N\)), and under broad nonpositivity conditions of Perron--Frobenius type it hosts the global ground state. Excitations outside the totally symmetric spatial sector organize into nontrivial permutation multiplets; the standard representation \([N-1,1]\) is particularly relevant to spin-wave and tagged-impurity excitations in ferromagnetic bosonic gases~\cite{Fuchs2005,Zvonarev2007,Kunimi2015}, while the lowest non-symmetric threshold \(\Dns\) may in general be attained in other representations.

Two basic questions arise for this non-symmetric spectrum. First, how tightly do equal-time and static ground-state responses bound the excitation gap \(\Dst\) in the standard representation \([N-1,1]\) (obtained from the single-impurity or single-spin-flip label space \([N] \oplus [N-1,1]\) by projecting out \([N]\))? In the spirit of the Feynman--Bijl relation~\cite{Bijl1940,Feynman1954} and the Lieb--Schultz--Mattis (LSM) twist construction~\cite{LSM1961,Oshikawa2000,Hastings2004,NachtergaeleSims2007}, one may apply either a bare single-particle momentum boost \(U_i = \ee^{\ii q x_i}\) or an adiabatically dressed twist parameterized by a flux per unit length \(A = \theta/L\)~\cite{Kohn1964,Scalapino1993,Oshikawa2003}. While bare boosts probe the static structure factor \(S(q)\) and directional kinetic energy \(\kappa_x\), dressed twists probe the second derivative \(a = E''(0)\) of the finite-volume ground-state energy together with the Fubini--Study quantum metric \(g_{AA}\)~\cite{ProvostVallee1980,Souza2000,Resta2011}. Whether twist curvature \(a\) alone, or even the full ground-state twist branch and quantum metric, suffices to bound \(\Dst\) from above is subtle once bosonic states are projected out.

Second, even when \(\Dst\) is controlled from above, is the lowest non-symmetric gap \(\Dns\) actually attained in the standard representation \([N-1,1]\)? On a one-dimensional open interval with hard-wall or Neumann boundary conditions, the classical Lieb--Mattis theorem~\cite{LiebMattis1962} (and its \(\mathrm{SU}(N)\) Hubbard-chain extension~\cite{Hakobyan2010}) orders the lowest energies of real scalar Schr\"odinger operators monotonically by Young-diagram dominance, forcing \(\Dns = \Dst\) because \([N-1,1]\) dominates every other non-symmetric partition. Lieb and Mattis explicitly excluded periodic boundary conditions from their level-ordering theorem; numerical violations of the expected spin ordering have been reported on periodic electronic Hubbard chains~\cite{RiiserRavndal1993}, while related one-dimensional settings with prescribed permutation symmetry or multi-particle exchange include impenetrable Bose--Fermi systems, contact-interaction models, and cyclic exchange in quantum crystals~\cite{Girardeau1960,Sutherland1968,Thouless1965}.

\subsection{Main results}\label{subsec:overview}

In this paper, we answer both questions through four groups of nonperturbative theorems, formalized as \(59\) statements proved without uncontrolled approximations and mechanically verified in Lean~4.36.0~\cite{Lean4,Mathlib} (supplemented by exact finite rational cross-checks and physical discussion).

\paragraph{1. Structure-factor bounds with density-coupled baths (Section~\ref{sec:fsum}).}
For any unitary action of \(S_I\) (\(N = \abs{I}\)) on a complex inner product space \(E\), the Reynolds projector \(Q_i = \Pst - \PB\) maps any equivariant family of unit vectors \(V_i = U_i\Omega\) into the \(i\)-tagged standard subspace with squared norm \(1 - S(q)/N\); for any permutation-invariant Hamiltonian whose \(i\)-tagged standard sector is nonempty, the tagged variational bottom coincides with the bottom of the full standard isotypic sector regardless of multiplicity (Theorems~\ref{thm:reynolds}--\ref{thm:multiplicity}). For nearest-neighbor hopping Hamiltonians coupled to an arbitrary commuting remainder \(D\) (including arbitrary density-dependent symmetric bath operators on an arbitrary complex inner product space \(F\)), averaging opposite momenta \(\pm q\) cancels all inter-particle cross terms and yields the exact \(f\)-sum identity and the gap bound
\begin{equation}\label{eq:intro-fsum}
  \Dns \le \Dst \le \frac{N - 1}{N - S(q)}\,(1 - \cos q)\,\kappa_x
\end{equation}
whenever \(S(q) < N\), without assuming simplicity, reality, or finite bath dimension, and extending at fixed volume along any nontrivial filter to nets of approximate symmetric ground states (directly bounding the tagged standard gap and hence the full standard gap by inclusion; Theorems~\ref{thm:two-directions}--\ref{thm:bath-threshold}). Conversely, an explicit \(18\)-state real two-particle three-site shared-bath model exhibits an orthogonal bosonic ground doublet \((z, Jz)\) for which the two opposite-momentum boost numerators split strictly (\(M_+ < M_-\)) despite equal trial weights, demonstrating that under ground-state degeneracy, specifying a single orientation need not reproduce the opposite-momentum \(f\)-sum average even for real Hamiltonians (Theorem~\ref{thm:doublet}).

\paragraph{2. Graph twist curvature (Section~\ref{sec:curvature}).}
On every finite connected configuration graph with strictly positive individual transition rates \(t_e > 0\) and arbitrary real diagonal potential \(D\), we prove from first principles that the zero-flux ground state \(p > 0\) is unique, that the true ground-state energy \(E(A)\) is \(C^2\) at \(A = 0\), and that
\begin{equation}\label{eq:intro-curvature}
  a = E''(0) = 2 \min_{f : V \to \R} \sum_{e : u_e \to v_e} t_e p_{u_e} p_{v_e} (d_e + f_{v_e} - f_{u_e})^2,
\end{equation}
attained uniquely (among mean-zero phases \(\sum_v p_v^2 f_v = 0\)) at the parallel-transport tangent \(\dot{\Omega}(0) = \ii f p\) with Fubini--Study quantum metric \(g_{AA} = \sum_v p_v^2 f_v^2\) (Theorem~\ref{thm:curvature-formula}). This separates two sharp inequalities. For any color subset \(C \subseteq I\) of size \(\ell = \abs{C}\) on a translation-invariant graph satisfying the displacement-lift and covariance hypotheses of Section~\ref{subsec:winding}, the two-color momentum-\(k_L \ell\) gap obeys the unweighted winding bound \(\Delta_C(k_L \ell) \le k_L^2 E_C''(0)/2\), with the two-color gap vanishing if and only if \(L \mid \ell\); however, the two-color sector always contains the bosonic momentum-\(k_L \ell\) subspace \(\mathcal{B}(k_L \ell) \subseteq \mathcal{W}_C(k_L \ell)\), so when \(\ell = 1\) and both \(\mathcal{B}(k_L)\) and the \(i\)-tagged standard momentum-\(k_L\) sector \(\mathcal{S}_i(k_L)\) are nonempty it reduces to \(\min(\Delta(\mathcal{B}(k_L)), \Delta(\mathcal{S}_i(k_L)))\) (Theorems~\ref{thm:winding-lsm}--\ref{thm:single-label}). Moreover, requiring positivity only after summing parallel transitions admits a counterexample for every \(L \ge 3\) with \(E''(0) = 0\) and strictly positive momentum-\(k_L\) gap (Theorem~\ref{thm:signed-paths}). By contrast, projecting the dressed one-particle twist at fundamental momentum \(k_L = 2\pi/L\) strictly into the standard sector introduces the dressed projection weight \(\pd = \norm{Q_i(p V_i)}^2\), yielding
\begin{equation}\label{eq:intro-dressed}
  \pd \Dst \le \frac{1}{2} k_L^2 a,
  \qquad
  \sqrt{\pd} \ge \max\bigl\{0,\ \sqrt{\pbare} - \abs{k_L}\sqrt{g_{AA}}\bigr\},
\end{equation}
with the same lower bound holding when \(f_i\) is centered by the label mean \(\bar f\) (Theorem~\ref{thm:dressed-twist}).

\paragraph{3. Lattice counterexamples to curvature-only bounds (Section~\ref{sec:counterexamples}).}
Differentiating \(E(A)\) at fixed finite \((N, L)\) prior to taking large-system limits, we show via three progressively stronger translation-invariant one-dimensional lattice models that the factor \(\pd\) in~\eqref{eq:intro-dressed} cannot be eliminated:
\begin{itemize}
  \item In the \emph{contiguous-block model} (\(L = N + d\), fixed \(d \ge 0\)), the exact spectrum gives \(\Dst = 2J(1 - \cos(\pi/N))\), \(a = 2v\), \(g_{AA} = (N^2 - 1)/12\), \(\pd = 0\) identically, and for every fixed \(J \ge 0\) and \(v > 0\), \(\Dst / (\half k_L^2 a) \to J/(4v)\). In particular, the entire data tuple \((S, g_{AA}, a, \{(\Omega(A), E(A))\}_{\abs{A} < k_L/2})\) is strictly independent of \(J > 0\) at every system size, proving that no predicate of ground-state geometry and twist branches on \(\abs{A} < k_L/2\) can decide either an asymptotic fixed-constant bound \(C > 0\) or eventual boundedness of the gap-to-curvature ratio (Theorems~\ref{thm:seat-family}--\ref{thm:seat-impossibility}).
  \item In the \emph{movable local obstacle model} (\(t, v > 0\) fixed, \(M = L - 1 \to \infty\), \(N/L \to \rho > 0\)), one-body density is uniform, \(S = 1 + (N - 1)/M^2 \to 1\), \(0 \le a \le 2t(M - 1)/(NM) \to 0\), yet every non-symmetric state satisfies \(\Dns \ge 2t(1 - \cos(\pi/M))\) and \(\liminf L^2 \Dst \ge \pi^2 t\), violating every \(B k_L^2 a/2 + o(L^{-2})\) bound for a single fixed Hamiltonian sequence (Theorems~\ref{thm:block-finite}--\ref{thm:block-density}).
  \item In the \emph{pure-particle ring without auxiliary degrees of freedom} (\(N = L = n + 122 \ge 122\), standard unit hopping \(t = 1\), and a purely occupation-dependent many-body potential constructed from a covering-arc mixture of excluded gap width \(w = \lceil \sqrt{L} \rceil\), arc length \(M = L - w\), and weight \(\eta = \ee^{-w}\)), one-body density is uniform, \(S \le 3\), \(\limsup L a \le 2\), and \(\liminf L^2 \Dns \ge \pi^2\), again violating every \(B k_L^2 a/2 + o(L^{-2})\) bound with no auxiliary degrees of freedom (Theorems~\ref{thm:pure-finite}--\ref{thm:pure-limit}).
\end{itemize}

\paragraph{4. Periodic-ring sector reversal (Sections~\ref{sec:ring}--\ref{sec:bh}).}
Turning to the ordering of non-symmetric sectors on periodic rings, we first analyze unit-occupancy \(N\)-site rings (\(N \ge 4\)) with collective one-step cycle exchange \(J > 0\) and all-to-all pair exchange \(\varepsilon > 0\). Constructing explicit column-difference generators and proving irreducibility and equivalence of two-row harmonic modules from first principles, we identify \([N-1,1]\) and \([N-2,2]\) with the full eigenspaces of the complete-transposition Laplacian, prove that every nonzero right-invariant non-symmetric subspace disjoint from both generator classes lies strictly above \(2(N-1)\varepsilon\), and derive the exact crossing formula
\begin{equation}\label{eq:intro-crossing}
  \Dns = \min\bigl\{N\varepsilon + 2J\bigl(1 - \cos(2\pi/N)\bigr),\ 2(N-1)\varepsilon\bigr\},
\end{equation}
switching between \([N-1,1]\) and \([N-2,2]\) at \(2J(1 - \cos(2\pi/N)) = (N-2)\varepsilon\), together with all five \(S_4\) floors \(0, 10, 6, 8, 24\) at \(N = 4, J = 3, \varepsilon = 1\) (Theorems~\ref{thm:ring-irreducible}--\ref{thm:ring-four}). Finally, on all \(5^4 = 625\) configurations of the standard four-particle five-site repulsive Bose--Hubbard ring~\cite{Fisher1989} with ordinary single-particle hopping \(t = 1\) and on-site interaction \(U\sum_x \binom{n_x}{2}\), we prove that the bosonic ground state is unique, positive, and lies strictly below the non-symmetric energy floor \(E_{\mathrm{ns}}^{\mathrm{BH}}(U)\) for every finite \(U \in \R\), that \([3,1]\) achieves \(E_{\mathrm{ns}}^{\mathrm{BH}}(0) = -8 + 2(1 - \cos(2\pi/5))\) (gap \(2(1 - \cos(2\pi/5))\) above \(E_{\mathrm{gs}}^{\mathrm{BH}}(0) = -8\)) at \(U = 0\), and that at \(U = 1000\) exact Schur-complement elimination across the six collision-free \(20\)-cycles reverses the lowest non-symmetric sector to the three-row spatial representation \([2,1,1]\):
\begin{equation}\label{eq:intro-bh}
  E_{\mathrm{ns}} = E_{[2,1,1]} < -\frac{2006}{1000} < E_{[2,2]} \le -2 < -\frac{198}{100} < \min\bigl\{E_{[3,1]},\ E_{[1^4]}\bigr\}
\end{equation}
(Theorems~\ref{thm:bh-decomposition}--\ref{thm:bh-inversion}).

\subsection{Conventions}\label{subsec:conventions}

We set \(\hbar = 1\) and the lattice spacing to unity, write \(k_L := 2\pi/L\) for the fundamental reciprocal wavevector on a periodic ring \(\Z/L\Z\), and denote the nearest-neighbor cosine dispersion by
\begin{equation}\label{eq:disp-def}
  \Ddisp(x) := 2(1 - \cos x).
\end{equation}
Given a nonnegative quadratic weight functional \(W : X \to \R\), an energy quadratic form \(B : X \to \R\), and a sector predicate \(P : X \to \{\mathrm{true}, \mathrm{false}\}\), we define the variational infimum
\begin{equation}\label{eq:bottom-def}
  \inf_{P} \frac{B}{W} := \inf \bigl\{ B(x) / W(x) : x \in X,\ P(x),\ W(x) > 0 \bigr\}
\end{equation}
as the totalized real-valued infimum in \(\R\) (agreeing with the greatest lower bound whenever the set is nonempty and bounded below, and returning \(0\) on empty or unbounded-below sets, matching Lean's real-valued infimum). Whenever a theorem asserts a physical spectral gap or equates two sector infima, nonemptiness of the relevant sectors is explicitly assumed or established; the formal value \(-E_0\) returned on an empty sector is never interpreted as a physical spectral gap. All twist derivatives \(E''(0)\) are evaluated at fixed finite volume before any sequence limit in \(n \to \infty\).

The main text (Sections~\ref{sec:fsum}--\ref{sec:discussion}) is written entirely in standard mathematical-physics notation. Appendix~\ref{app:verification} collects the complete concordance between the \(24\) theorems and \(1\) proposition of Sections~\ref{sec:fsum}--\ref{sec:bh} and the \(59\) top-level verified targets in the accompanying standalone Lean~4.36.0 codebase (publicly available at \url{https://github.com/takkyu2/permutation-lsm-gap-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25696021}, across \(122\) modules whose exported theorem payload and reachable dependencies were independently checked by both Lean's kernel and an independent external verifier), while distinguishing those formal targets from elementary corollaries, finite rational cross-checks, and physical remarks.

\section{Structure-Factor Bounds for the Standard Sector}\label{sec:fsum}

We begin in an abstract complex inner product space requiring neither finite dimensionality nor completeness, and then specialize to lattice particles coupled to an arbitrary density-sensitive bath and to an exact \(18\)-state real degenerate doublet.

\subsection{Reynolds projection onto the standard sector}\label{subsec:reynolds}

Let \(I\) be a finite nonempty label set with cardinality \(N = \abs{I}\), and let \(S_I\) denote the symmetric group on \(I\). Let \(E\) be a complex inner product space (for example, a common invariant domain of an unbounded Hamiltonian equipped with its physical inner product \(\ip{\cdot}{\cdot}\), linear in the second argument), carrying a unitary representation \(R : S_I \to \mathcal{U}(E)\) satisfying \(R_1 = \mathrm{id}_E\) and \(R_{gh} = R_g R_h\). Define the full bosonic average \(\PB\), the stabilizer average \(\Pst\) for a marked label \(i \in I\), and their difference \(Q_i\) by
\begin{equation}\label{eq:reynolds-def}
  \PB x := \frac{1}{N!} \sum_{g \in S_I} R_g x,
  \qquad
  \Pst x := \frac{1}{(N-1)!} \sum_{\substack{g \in S_I \\ g(i) = i}} R_g x,
  \qquad
  Q_i x := \Pst x - \PB x.
\end{equation}
We call a vector \(x \in E\) \emph{non-symmetric} if \(\PB x = 0\), and \emph{\(i\)-tagged standard} if \(\PB x = 0\) and \(R_g x = x\) for all \(g \in S_I\) with \(g(i) = i\). A family \(V : I \to E\) is \emph{equivariant} if \(R_g V_j = V_{g(j)}\) for all \(g \in S_I\) and \(j \in I\). The \emph{full standard isotypic subspace} \(\mathcal{H}_{\mathrm{st}} \subseteq E\) is the complex linear span of all components \(V_j\) of equivariant zero-sum families:
\begin{equation}\label{eq:standard-space}
  \mathcal{H}_{\mathrm{st}} := \operatorname{span}_{\C} \Bigl\{ x \in E : \exists V : I \to E,\ \forall g, j\ R_g V_j = V_{g(j)},\ \sum_{k \in I} V_k = 0,\ \exists j \in I\ V_j = x \Bigr\}.
\end{equation}
No bound on the multiplicity of the standard representation \([N-1,1]\) in \(E\) is imposed. For a linear operator \(H : E \to E\), define its real energy form \(\mathcal{E}_H(x) := \operatorname{Re}\ip{x}{H x}\) and the sector bottom \(\Delta_H(P) := \inf_{P} \mathcal{E}_H(x)/\norm{x}^2\). Write \(\Dns := \Delta_H(\PB x = 0)\), \(\Delta_{\mathrm{st}, i} := \Delta_H(x \text{ is } i\text{-tagged standard})\), and \(\Dst := \Delta_H(x \in \mathcal{H}_{\mathrm{st}})\).

\begin{theorem}[Reynolds projection]\label{thm:reynolds}
For every \(i \in I\) and all \(x, y \in E\), the operator \(Q_i\) satisfies:
\begin{enumerate}
  \item \(Q_i^2 x = Q_i x\) and \(\ip{x}{Q_i y} = \ip{Q_i x}{y}\);
  \item \(Q_i x = x\) if and only if \(x\) is \(i\)-tagged standard;
  \item \(Q_i x \in \mathcal{H}_{\mathrm{st}}\).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
Because \(S_I\) and \(\mathrm{Stab}(i)\) are finite groups acting unitarily, both \(\PB\) and \(\Pst\) are orthogonal projections with \(\PB \Pst = \Pst \PB = \PB\). Hence \(Q_i = \Pst - \PB\) is an orthogonal projection onto \(\mathrm{ran}\,\Pst \cap \ker \PB\), which is precisely the \(i\)-tagged standard subspace. Setting \(V_j := R_{\tau_{ij}} Q_i x\) using transpositions \(\tau_{ij}\) (with \(V_i = Q_i x\)) yields an equivariant zero-sum family whose \(i\)-th component is \(Q_i x\), placing \(Q_i x \in \mathcal{H}_{\mathrm{st}}\).
\end{proof}

For any family \(V : I \to E\), define its static structure factor and zero-sum superposition by
\begin{equation}\label{eq:sf-phi-def}
  S(V) := \frac{1}{N} \Bigl\lVert \sum_{j \in I} V_j \Bigr\rVert^2,
  \qquad
  \Phi_\chi(V) := \sum_{j \in I} \chi_j V_j
  \qquad (\chi : I \to \C).
\end{equation}

\begin{theorem}[Gram norm and standard-projection weight]\label{thm:structure-factor}
Let \(V : I \to E\) be equivariant with \(\norm{V_j} = 1\) for all \(j \in I\), and set \(\bar V := N^{-1} \sum_{j \in I} V_j\). Then for every \(i \in I\),
\begin{equation}\label{eq:q-norm}
  Q_i V_i = V_i - \bar V,
  \qquad
  \norm{Q_i V_i}^2 = 1 - \frac{S(V)}{N}.
\end{equation}
Moreover, if \(N > 1\) and \(\sum_{j \in I} \chi_j = 0\), then \(\Phi_\chi(V) \in \mathcal{H}_{\mathrm{st}}\) and
\begin{equation}\label{eq:phi-norm}
  \norm{\Phi_\chi(V)}^2 = \frac{N - S(V)}{N - 1} \sum_{j \in I} \abs{\chi_j}^2.
\end{equation}
\end{theorem}

\begin{proof}[Proof outline]
By equivariance, \(\Pst V_i = V_i\) and \(\PB V_i = \bar V\), giving \(Q_i V_i = V_i - \bar V\) and \(\norm{Q_i V_i}^2 = \norm{V_i}^2 - \norm{\bar V}^2 = 1 - S(V)/N\) by orthogonality of \(Q_i\) and \(\PB\). For \(N > 1\) and \(\sum_j \chi_j = 0\), \(V_j - \bar V\) forms an equivariant zero-sum family with \(\Phi_\chi(V) = \sum_j \chi_j (V_j - \bar V) \in \mathcal{H}_{\mathrm{st}}\); applying the standard-sector projection sum \((N - 1)\sum_j Q_j = N\,\mathrm{id}\) to \(\Phi_\chi(V)\) (equivalently, expanding the equivariant Gram matrix whose off-diagonal entries equal \((S(V) - 1)/(N - 1)\)) yields~\eqref{eq:phi-norm}.
\end{proof}

We now assume the ground-state hypotheses for a shifted Hamiltonian \(H : E \to E\) and a symmetric vector \(\Omega \in E\):
\begin{equation}\label{eq:ground-hyp}
  \norm{\Omega} = 1, \quad H\Omega = 0, \quad \mathcal{E}_H(x) \ge 0, \quad \ip{H x}{y} = \ip{x}{H y}, \quad R_g \Omega = \Omega, \quad H R_g = R_g H
\end{equation}
for all \(x, y \in E\) and \(g \in S_I\). Neither simplicity nor reality of \(\Omega\) is assumed.

\begin{theorem}[Multiplicity-independent equivalence of tagged and full standard gaps]\label{thm:multiplicity}
Under~\eqref{eq:ground-hyp}, assume \(N > 1\) and that there exists a nonzero \(i\)-tagged standard vector in \(E\). Then
\begin{equation}\label{eq:mult-eq}
  \Delta_{\mathrm{st}, i} = \Dst,
\end{equation}
and for every \(x \in E\), \(H Q_i x = Q_i H x\) and \(\mathcal{E}_H(Q_i x) \le \mathcal{E}_H(x)\).
\end{theorem}

\begin{proof}[Proof outline]
Permutation invariance of \(H\) implies \(H Q_i = Q_i H\); since \(Q_i\) is an orthogonal projection and \(\mathcal{E}_H \ge 0\), \(\mathcal{E}_H(x) = \mathcal{E}_H(Q_i x) + \mathcal{E}_H((1 - Q_i)x) \ge \mathcal{E}_H(Q_i x)\). On any equivariant zero-sum family \(V\), summing \(Q_j V_k\) over \(j \in I\) yields the operator identity \((N - 1)\sum_{j \in I} Q_j x = N x\) for every \(x \in \mathcal{H}_{\mathrm{st}}\). Summing \(\Delta_{\mathrm{st}, i} \norm{Q_j x}^2 \le \mathcal{E}_H(Q_j x)\) over \(j \in I\) (using equivariance to identify \(\Delta_{\mathrm{st}, j} = \Delta_{\mathrm{st}, i}\)) yields \(\Delta_{\mathrm{st}, i} \norm{x}^2 \le \mathcal{E}_H(x)\) on all of \(\mathcal{H}_{\mathrm{st}}\). The reverse inequality holds because the \(i\)-tagged standard sector is contained in \(\mathcal{H}_{\mathrm{st}}\) and is nonempty.
\end{proof}

\subsection{Opposite-momentum \(f\)-sum bound}\label{subsec:nearest}

To capture nearest-neighbor hopping along one lattice axis in the presence of arbitrary interactions, transverse hopping, and baths, we introduce pairwise commuting unitary phase operators \(U_i \in \mathcal{U}(E)\) (\(i \in I\)) and linear operators \(D, T_j, B_j : E \to E\) satisfying the nearest-neighbor algebraic relations at wavevector \(q \in \R\):
\begin{equation}\label{eq:nearest-hyp}
\begin{aligned}
  H v &= D v - \sum_{j \in I} (T_j v + B_j v), & \ip{T_j v}{w} &= \ip{v}{B_j w}, & D U_i &= U_i D, \\
  U_i U_j &= U_j U_i, & T_j U_i &= \ee^{\ii q \delta_{ij}} U_i T_j, & B_j U_i &= \ee^{-\ii q \delta_{ij}} U_i B_j,
\end{aligned}
\end{equation}
together with equivariance \(R_g U_i = U_{g(i)} R_g\) for all \(g \in S_I\), \(i \in I\). Note that no positivity assumption is placed on the hopping amplitudes inside \(T_j\) and \(B_j\). Define the negated directional kinetic energy per particle by
\begin{equation}\label{eq:kappa-def}
  \kappa_x := \frac{1}{N} \sum_{j \in I} \operatorname{Re}\ip{\Omega}{(T_j + B_j)\Omega}.
\end{equation}

\begin{theorem}[Two-orientation \(f\)-sum identity]\label{thm:two-directions}
Under~\eqref{eq:ground-hyp} and~\eqref{eq:nearest-hyp} with equivariant \(U_i\), let \(N > 1\) and \(\chi : I \to \C\) satisfy \(\sum_{i \in I} \chi_i = 0\). Setting \(V^+_i := U_i \Omega\) and \(V^-_i := U_i^{-1} \Omega\),
\begin{equation}\label{eq:two-dir-id}
  \frac{1}{2}\Bigl(\mathcal{E}_H\bigl(\Phi_\chi(V^+)\bigr) + \mathcal{E}_H\bigl(\Phi_{\bar\chi}(V^-)\bigr)\Bigr)
  = (1 - \cos q)\,\kappa_x \sum_{i \in I} \abs{\chi_i}^2.
\end{equation}
\end{theorem}

\begin{theorem}[Structure-factor LSM bound]\label{thm:nearest}
Under~\eqref{eq:ground-hyp} and~\eqref{eq:nearest-hyp} with equivariant \(U_i\), let \(i \in I\) and assume \(S(V^+) < N\) (which automatically implies \(N \ge 2\)). Then
\begin{equation}\label{eq:nearest-bound}
  \Dns \le \Delta_{\mathrm{st}, i} \le \frac{N - 1}{N - S(V^+)}\,(1 - \cos q)\,\kappa_x.
\end{equation}
\end{theorem}

\begin{proof}[Proof outline for Theorems~\ref{thm:two-directions} and~\ref{thm:nearest}]
Commuting \(H\) past \(U_j\) via~\eqref{eq:nearest-hyp} gives \(H U_j v = U_j(H v + K_j(q) v)\) with kick operator \(K_j(q) := (1 - \ee^{\ii q}) T_j + (1 - \ee^{-\ii q}) B_j\), and similarly \(H U_j^{-1} v = U_j^{-1}(H v + K_j(-q) v)\). Because \(K_j(q)\) commutes with \(U_l\) for \(l \neq j\) and \(H\Omega = 0\), Hermiticity of \(H\) yields the exact off-diagonal cancellation
\begin{equation}\label{eq:offdiag-cancel}
  \ip{U_i \Omega}{H U_j \Omega} + \ip{U_j^{-1}\Omega}{H U_i^{-1}\Omega} = 0
  \qquad (i \neq j).
\end{equation}
On the diagonal \(i = j\), \(K_i(q) + K_i(-q) = 2(1 - \cos q)(T_i + B_i)\), and equivariance equates \(\mathcal{E}_H(U_i\Omega) + \mathcal{E}_H(U_i^{-1}\Omega)\) to its label average \(2(1 - \cos q)\kappa_x\). Expanding the quadratic forms in~\eqref{eq:two-dir-id} cancels all \(i \neq j\) terms by~\eqref{eq:offdiag-cancel} and yields Theorem~\ref{thm:two-directions}. For Theorem~\ref{thm:nearest}, both trial states \(Q_i U_i \Omega\) and \(Q_i U_i^{-1}\Omega\) lie in the \(i\)-tagged standard sector and share the same squared norm \(1 - S(V^+)/N > 0\) (since \(S(V^-) = S(V^+)\) by commutation of \(U_i\)); adding their variational inequalities and invoking~\eqref{eq:offdiag-cancel} yields~\eqref{eq:nearest-bound}.
\end{proof}

Earlier variational spin-wave bounds were obtained by Yang and Li~\cite{YangLi2003} and by Kunimi and Saito~\cite{Kunimi2015}; subtracting the totally symmetric component via \(Q_i\) introduces the exact denominator factor \((N - 1)/(N - S(q))\), which diverges as \(S(q) \uparrow N\) for \(N > 1\) (where the boost acts increasingly inside the bosonic sector; for \(N = 1\), \(S(q) = 1 = N\) identically) and approaches unity for a macroscopic system with \(S(q) = O(1)\).

\subsection{Density-coupled lattice baths}\label{subsec:bath}

We now instantiate the abstract bound on a one-dimensional periodic lattice \(\Z/L\Z\) (\(L \ge 1\)) coupled to an arbitrary bath space \(F\) (any complex inner product space, not assumed finite-dimensional or complete). Particle configurations are \(x : I \to \Z/L\Z\), with site-occupation profile \(n_a(x) := \sum_{j \in I} \mathbf{1}_{x_j = a}\). On \(\ell^2((\Z/L\Z)^I; F)\), permutations act only on particle labels via \((R_g z)(x) = z(x \circ g)\) (which satisfies \(R_{gh} = R_g R_h\) and \(R_g U_i = U_{g(i)} R_g\)), unitary boosts act by \((U_i z)(x) = \ee^{\ii k_L x_i} z(x)\), and the Hamiltonian with real hopping \(t \in \R\) and arbitrary occupation-dependent symmetric bath operators \(W(n) : F \to F\) (\(\ip{W(n) u}{v}_F = \ip{u}{W(n) v}_F\)) is
\begin{equation}\label{eq:bath-ham}
  (H_{W,t} z)(x) = W(n(x)) z(x) - t \sum_{j \in I} \bigl(z(x + e_j) + z(x - e_j)\bigr),
\end{equation}
where \((x \pm e_j)_l = x_l \pm \delta_{jl} \pmod{L}\).

\begin{theorem}[Density-coupled lattice bath]\label{thm:bath}
Let \(N > 1\), \(L \ge 1\), \(t \in \R\), and suppose \(W(n)\) is symmetric on \(F\) for every \(n : \Z/L\Z \to \Nat\), with \(\mathcal{E}_{H_{W,t}}(z) \ge 0\) for all \(z\). If \(\Omega \in \ell^2((\Z/L\Z)^I; F)\) satisfies \(H_{W,t}\Omega = 0\), \(\norm{\Omega} = 1\), \(\Omega(x \circ g) = \Omega(x)\) for all \(g \in S_I\), and \(S(V^+) < N\) for \(V^+_j = U_j \Omega\), then for every \(i \in I\),
\begin{equation}\label{eq:bath-bound}
\begin{aligned}
  \norm{Q_i U_i \Omega}^2 &= 1 - \frac{S(V^+)}{N},
  \qquad
  \Delta_{\mathrm{st}, i} = \Dst, \\
  \Dns &\le \Dst \le \frac{N - 1}{N - S(V^+)}\,(1 - \cos k_L)\,\kappa_x(\Omega).
\end{aligned}
\end{equation}
\end{theorem}

When \(F\) is infinite-dimensional, \(H_{W,t}\) need not attain its ground-state energy at a normalizable eigenvector \(\Omega\). The next theorem passes directly to approximate symmetric ground nets along any nontrivial filter \(\mathcal{F}\) at fixed \(L\).

\begin{theorem}[Approximate ground threshold at fixed volume]\label{thm:bath-threshold}
Assume \(W(n)\) is symmetric on \(F\), \(\mathcal{E}_{H_{W,t}} \ge 0\), and \(i \in I\). Let \(\{z_\alpha\}\) be a net in \(\ell^2((\Z/L\Z)^I; F)\) along a nontrivial filter \(\mathcal{F}\) such that \(\norm{z_\alpha} = 1\), \(z_\alpha(x \circ g) = z_\alpha(x)\) for all \(\alpha\) and \(g \in S_I\), and
\begin{equation}\label{eq:threshold-limits}
  \norm{H_{W,t} z_\alpha} \to 0,
  \qquad
  S(U_\cdot z_\alpha) \to S < N,
  \qquad
  \kappa_x(z_\alpha) \to \kappa
\end{equation}
along \(\mathcal{F}\). Then
\begin{equation}\label{eq:threshold-bound}
  \Dns \le \Delta_{\mathrm{st}, i} \le \frac{N - 1}{N - S}\,(1 - \cos k_L)\,\kappa.
\end{equation}
\end{theorem}

\begin{proof}[Proof outline]
For any normalized symmetric vector \(z\) without assuming \(H z = 0\), the off-diagonal cancellation~\eqref{eq:offdiag-cancel} acquires a Cauchy--Schwarz residual bounded by \(\abs{\ip{U_i z}{H U_j z} + \ip{U_j^{-1} z}{H U_i^{-1} z}} \le 2\norm{H z}\), while the diagonal identity acquires \(2\mathcal{E}_H(z) \le 2\norm{H z}\). Combining both estimates gives the quantitative finite-residual inequality
\begin{equation}\label{eq:residual-ineq}
  \bigl(N - S(U_\cdot z)\bigr)\Delta_{\mathrm{st}, i}
  \le (N - 1)\bigl[(1 - \cos k_L)\,\kappa_x(z) + 2\norm{H_{W,t} z}\bigr].
\end{equation}
Taking the limit along \(\mathcal{F}\) and dividing by \(N - S > 0\) yields~\eqref{eq:threshold-bound}; eventual positivity of \(N - S(U_\cdot z_\alpha)\) also guarantees nonemptiness of the \(i\)-tagged standard sector and hence \(\Dns \le \Delta_{\mathrm{st}, i}\).
\end{proof}

\subsection{Directional asymmetry in a real degenerate doublet}\label{subsec:doublet}

If the symmetric ground state \(\Omega\) is invariant under an antiunitary real structure \(J\) commuting with \(H\) and interchanging \(U_i \leftrightarrow U_i^{-1}\), then the forward and backward numerators \(M_+ = \mathcal{E}_H(\Phi_\chi(V^+))\) and \(M_- = \mathcal{E}_H(\Phi_{\bar\chi}(V^-))\) coincide automatically. When the ground space is degenerate, however, individual bosonic ground states need not be \(J\)-invariant; while each orientation still supplies a valid variational upper bound (and \(J\)-invariant combinations such as \((z + J z)/\sqrt{2}\) or decoupled baths can still satisfy \(M_+ = M_-\)), no general identity equates a single chosen orientation to the opposite-momentum \(f\)-sum average, as shown by the explicit real doublet below with \(M_+ < M_-\).

Consider \(N = 2\) particles on a three-site ring (\(L = 3\)) coupled to a shared two-level system (\(\sigma_y\) eigenbasis, \(\eta \in \{\mathrm{true}, \mathrm{false}\}\)) at unit hopping and unit coupling. In the momentum basis \((m_1, m_2, \eta) \in (\Z/3\Z)^2 \times \{\mathrm{true}, \mathrm{false}\}\) (\(18\) basis states), the kinetic energy is \(K(m_1, m_2, \eta) = 3(\mathbf{1}_{m_1 \neq 0} + \mathbf{1}_{m_2 \neq 0})\), the bath-flip maps act via \(\sigma_1(m_1, m_2, \eta) = (m_1 + \nu(\eta), m_2, \neg\eta)\) and \(\sigma_2(m_1, m_2, \eta) = (m_1, m_2 + \nu(\eta), \neg\eta)\) where \(\nu(\mathrm{true}) = 1\) and \(\nu(\mathrm{false}) = 2 \pmod{3}\), the bath interaction is \((V_{\mathrm{db}} z)(x) := -(z(\sigma_1 x) + z(\sigma_2 x))\), and the shifted Hamiltonian is
\begin{equation}\label{eq:doublet-H}
  (H_{\mathrm{db}}(s) z)(x) = \bigl(K(x) + s\bigr) z(x) + (V_{\mathrm{db}} z)(x).
\end{equation}
Define the antiunitary real structure \((J z)(m_1, m_2, \eta) := \overline{z(-m_1, -m_2, \neg\eta)}\), particle transposition \(\tau(m_1, m_2, \eta) = (m_2, m_1, \eta)\), momentum shift operators \((U_m z)(m_1, m_2, \eta) = z(m_1 - m, m_2, \eta)\) and \((W_m z)(m_1, m_2, \eta) = z(m_1, m_2 - m, \eta)\), and standard-sector probes \(F_m z := U_m z - W_m z\) for \(m \in \Z/3\Z\). Let
\begin{equation}\label{eq:doublet-poly}
  P(s) := \bigl(s(s+3) - 2\bigr)\bigl((s+6)^2 - 2\bigr) - s(s+6).
\end{equation}

\begin{theorem}[Real structure and strict directional asymmetry]\label{thm:doublet}
For every \(s \in \R\), \(H_{\mathrm{db}}(s)\) is Hermitian, commutes with particle transposition \(\tau\) and with the antiunitary involution \(J\), and satisfies \(V_{\mathrm{db}} U_m = U_m V_{\mathrm{db}}\), \(V_{\mathrm{db}} W_m = W_m V_{\mathrm{db}}\), \(J F_m = F_{-m} J\), \(F_m^\dagger = F_{-m}\), \(\norm{F_m z}^2 = \norm{F_{-m} z}^2\), and \(\mathcal{E}_{H_{\mathrm{db}}(s)}(F_m z) = \mathcal{E}_{H_{\mathrm{db}}(s)}(F_{-m} z)\) whenever \(J z = z\). Furthermore, there exist \(s \in [1/2, 1]\) with \(P(s) = 0\) and a unit vector \(z \in \C^{18}\) such that:
\begin{enumerate}
  \item \(z\) and \(J z\) are orthogonal, normalized, particle-symmetric ground states: \(\norm{z} = \norm{J z} = 1\), \(z \circ \tau = z\), \((J z) \circ \tau = J z\), \(\ip{z}{J z} = 0\), \(H_{\mathrm{db}}(s) z = H_{\mathrm{db}}(s)(J z) = 0\), and \(\mathcal{E}_{H_{\mathrm{db}}(s)}(y) \ge 0\) for all \(y \in \C^{18}\);
  \item the forward and backward standard-probe energies split strictly:
  \begin{equation}\label{eq:doublet-split}
    \mathcal{E}_{H_{\mathrm{db}}(s)}(F_1 z) < \mathcal{E}_{H_{\mathrm{db}}(s)}(F_2 z).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
Since \(P(1/2) = -213/16 < 0 < 87 = P(1)\), the intermediate value theorem supplies a root \(s \in [1/2, 1]\). Setting \(a = 2((s+6)^2 - 2)\), \(b = s((s+6)^2 - 2)\), \(c = s(s+6)\), and \(d = 2s\), let \(\tilde z\) be the unnormalized six-component vector supported on \(\{(0,0,\mathrm{t}): a,\ (1,2,\mathrm{t}), (2,1,\mathrm{t}): c,\ (1,0,\mathrm{f}), (0,1,\mathrm{f}): b,\ (2,2,\mathrm{f}): d\}\), and set \(z = r \tilde z\) with \(r = (a^2 + 2b^2 + 2c^2 + d^2)^{-1/2}\). Then \(H_{\mathrm{db}}(s) z = 0\) and \(\tilde z\) has support completely disjoint from its reversed image \(J\tilde z\). Taking the sum \(w = \tilde z + J\tilde z + \mathbf{1}_{\mathrm{rem}}\), where \(\mathbf{1}_{\mathrm{rem}}\) equals \(1\) on the remaining six basis states outside \(\operatorname{supp}(\tilde z) \cup \operatorname{supp}(J\tilde z)\), yields a strictly positive supersolution obeying \(w(\sigma_1 x) + w(\sigma_2 x) \le (K(x) + s) w(x)\) on all \(18\) states, proving \(H_{\mathrm{db}}(s) \ge 0\) globally via edgewise Cauchy--Schwarz bounds. Direct evaluation yields \(\mathcal{E}_{H_{\mathrm{db}}(s)}(F_1 z) - \mathcal{E}_{H_{\mathrm{db}}(s)}(F_2 z) = -6 r^2 (b - d)^2 < 0\) because \(b - d = s((s+6)^2 - 4) > 0\).
\end{proof}

\section{Twist Curvature on Configuration Graphs}\label{sec:curvature}

We now pass from bare momentum boosts to adiabatic phase twists on arbitrary finite connected configuration graphs. Here the ground-state energy response \(E''(0)\) yields two sharply different spectral bounds depending on whether totally symmetric states are admitted or projected out.

\subsection{Variational curvature from Perron positivity}\label{subsec:curvature-formula}

Let \(V\) be a finite nonempty set of configurations (encoding both particle coordinates and any discrete bath state) and \(A\) a finite index set containing one oriented representative \(e : u_e \to v_e\) for each physical undirected transition, with strictly positive hopping amplitudes \(t_e > 0\) and an arbitrary real diagonal potential \(D : V \to \R\). Parallel transitions between the same pair of vertices and self-loops are permitted. Assume that the underlying undirected graph on \(V\) is connected.

Given a real edge-displacement assignment \(d : A \to \R\) and a per-length flux parameter \(a \in \R\), define the twisted energy quadratic form on \(z : V \to \C\) by
\begin{equation}\label{eq:raw-energy}
  \mathcal{H}_{d, a}(z)
  := \sum_{v \in V} D_v \abs{z_v}^2
     - 2 \sum_{e \in A} t_e \operatorname{Re}\bigl(\overline{z_{u_e}}\,\ee^{\ii a d_e}\,z_{v_e}\bigr),
\end{equation}
with squared norm \(\norm{z}^2 = \sum_{v \in V} \abs{z_v}^2\) and global variational ground-state energy
\begin{equation}\label{eq:raw-E}
  E_d(a) := \inf_{z \neq 0} \frac{\mathcal{H}_{d, a}(z)}{\norm{z}^2},
  \qquad
  E_0 := E_0(0).
\end{equation}
For any sector predicate \(P\) on \(V \to \C\), the zero-flux excitation gap is \(\Delta(P) := \inf_{P} \mathcal{H}_{0,0}(z)/\norm{z}^2 - E_0\) (following~\eqref{eq:bottom-def}, so on an empty sector this formal difference evaluates to \(-E_0\) and carries no physical gap interpretation). For a positive normalized vector \(p : V \to (0, \infty)\) (\(\sum_v p_v^2 = 1\)) and any real phase function \(f : V \to \R\), define the edge-weighted Dirichlet cost and weighted squared-phase functional
\begin{equation}\label{eq:price-metric}
  \mathcal{C}_{p, d}(f) := \sum_{e \in A} t_e p_{u_e} p_{v_e} (d_e + f_{v_e} - f_{u_e})^2,
  \qquad
  g_p(f) := \sum_{v \in V} p_v^2 f_v^2.
\end{equation}
Under the mean-zero parallel-transport gauge \(\sum_{v \in V} p_v^2 f_v = 0\), \(g_p(f)\) coincides with the Fubini--Study quantum metric \(\sum_v p_v^2 f_v^2 - (\sum_v p_v^2 f_v)^2\). We say that a real phase \(f : V \to \R\) \emph{generates the parallel-transport ground branch} for \((p, d)\) if there exists a curve \(z : \R \to (V \to \C)\) such that \(z(0) = p\), \(z'(0) = \ii f p\), \(\norm{z'(0)}^2 = g_p(f)\), and in a neighborhood of \(a = 0\) one has \(\norm{z(a)}^2 = 1\) and \(\mathcal{H}_{d, a}(z(a)) = E_d(a)\). The variational curvature formula below is closely related to the weighted Hodge decomposition and magnetic Hessian of graph Schr\"odinger operators studied by Colin de Verdi\`ere~\cite{ColindeVerdiere2013}; we give a self-contained derivation adapted to configuration graphs with individually resolved transitions and exact parallel-transport regularity.

\begin{theorem}[Perron positivity and variational twist curvature]\label{thm:curvature-formula}
For every finite connected hopping graph \((V, A, t, D)\) with \(t_e > 0\), there exists a vector \(p : V \to (0, \infty)\) with \(\norm{p}^2 = 1\) and \(\mathcal{H}_{0,0}(p) = E_0\) such that every zero-flux ground state \(z\) (satisfying \(\mathcal{H}_{0,0}(z) = E_0 \norm{z}^2\)) is a complex scalar multiple of \(p\). Moreover, for every edge displacement \(d : A \to \R\), the ground-state energy \(E_d\) is \(C^2\) at \(a = 0\), and there exists \(f : V \to \R\) such that:
\begin{enumerate}
  \item \(f\) generates the parallel-transport ground branch for \((p, d)\) and satisfies the gauge condition \(\sum_{v \in V} p_v^2 f_v = 0\);
  \item the second derivative \(E_d''(0)\) obeys the exact variational identity
  \begin{equation}\label{eq:curvature-id}
    E_d''(0) = 2 \mathcal{C}_{p, d}(f) = 2 \min_{g : V \to \R} \mathcal{C}_{p, d}(g).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
Compactness of the unit sphere gives a zero-flux minimizer; replacing it by its modulus cannot increase \(\mathcal{H}_{0,0}\), and the real stationarity equation together with \(t_e > 0\) and graph connectivity forces strict positivity \(p_v > 0\) everywhere. Writing \(\mu_v = p_v^2\) and \(c_e = t_e p_{u_e} p_{v_e}\), the ground-state similarity transform gives the exact identity
\begin{equation}\label{eq:ground-transform}
  \mathcal{H}_{d, a}(p z) - E_0 \norm{p z}^2
  = \sum_{e \in A} c_e \abs{\ee^{\ii a d_e} z_{v_e} - z_{u_e}}^2
\end{equation}
for all \(a \in \R\) and \(z : V \to \C\), immediately proving simplicity of \(p\) at \(a = 0\). On the finite-dimensional real-linearized eigenproblem \((a, \tilde z, \lambda) \mapsto (a, \mathcal{L}_a \tilde z - \lambda \mu \tilde z, \sum_v \mu_v \tilde z_v)\) on \(\R \times \C^V \times \C\), the differential at \((0, 1, 0)\) is injective because \(\ker \mathcal{L}_0 = \C \cdot 1\); the inverse function theorem produces a \(C^2\) local eigenbranch \(\tilde z(a)\) near \(a = 0\) with \(\tilde z(0) = 1\) (whose eigenvalue is real by Hermiticity), and compactness on the \(\mu\)-mean-zero unit sphere identifies this eigenvalue with the true minimum \(E_d(a) - E_0\) near \(a = 0\). Since \(E_d'(0) = 0\), applying L'H\^opital's rule to \((E_d(a) - E_0)/a^2\) and testing \(1 + a b\) for arbitrary complex tangents \(b : V \to \C\) gives \(E_d''(0)/2 \le \sum_e c_e \abs{\ii d_e + b_{v_e} - b_{u_e}}^2\), with equality for \(b = \tilde z'(0)\). Separating real and imaginary parts forces the real part of \(b\) to be constant and hence zero by \(\sum_v \mu_v b_v = 0\), yielding \(\tilde z'(0) = \ii f\) with the unique mean-zero minimizer \(f\) (under the gauge \(\sum_v p_v^2 f_v = 0\)) and \(\sum_v p_v^2 \abs{\tilde z'_v(0)}^2 = g_p(f)\). Multiplying back by \(p\) and normalizing gives the physical parallel-transport ground branch \(z(a) := p\,\tilde z(a) / \norm{p\,\tilde z(a)}\) with \(z(0) = p\), \(z'(0) = \ii f p\), and \(\norm{z'(0)}^2 = g_p(f)\).
\end{proof}

\subsection{Two-color winding bound}\label{subsec:winding}

To relate \(E_d''(0)\) to finite-momentum excitations, let \(R : S_I \to \operatorname{Sym}(V)\) be a group homomorphism describing particle relabeling on configurations, let \(T \in \operatorname{Sym}(V)\) be a lattice translation commuting with every \(R_s\), and let \(x : I \to (V \to \R)\) be real lifts of the particle coordinates. A graph symmetry \(s \in \operatorname{Sym}(V)\) \emph{carries} displacement \(d\) to \(d'\) if \(D_{s(v)} = D_v\) and there exists a bijection \(r \in \operatorname{Sym}(A)\) preserving \(t_{r(e)} = t_e\) such that either \((u_{r(e)}, v_{r(e)}, d'_{r(e)}) = (s(u_e), s(v_e), d_e)\) or \((u_{r(e)}, v_{r(e)}, d'_{r(e)}) = (s(v_e), s(u_e), -d_e)\) on every edge \(e \in A\). A displacement \(d : A \to \R\) \emph{lifts} a real coordinate function \(X : V \to \R\) modulo period \(L > 0\) if for every \(e \in A\) there exists \(m_e \in \Z\) with \(d_e = X(v_e) - X(u_e) + m_e L\).

Fix a color subset \(C \subseteq I\) of cardinality \(\ell := \abs{C}\), and write \(X_C(v) := \sum_{i \in C} x_i(v)\). A permutation \(s \in S_I\) \emph{preserves color} \(C\) if \(s(i) \in C \iff i \in C\) for all \(i \in I\). Define the \emph{two-color momentum-\(p\) sector} \(\mathcal{W}_{C}(p)\) by the conditions
\begin{equation}\label{eq:twocolor-def}
  z(R_s v) = z(v) \quad (\forall s \in S_I \text{ preserving } C),
  \qquad
  z(T v) = \ee^{\ii p} z(v) \quad (\forall v \in V).
\end{equation}
We say that \((d, L, R, T, C, x)\) satisfies the \emph{winding-symmetry hypotheses} if \(L > 0\), \(x_{s(i)}(R_s v) = x_i(v)\), \(x_i(T v) - x_i(v) - 1 \in L\Z\), \(R_s T = T R_s\), every \(R_s\) carries \(0\) to \(0\), \(T\) and every \(C\)-preserving \(R_s\) carry \(d\) to \(d\), and \(d\) lifts \(X_C\) modulo \(L\).

\begin{theorem}[Two-color winding LSM bound]\label{thm:winding-lsm}
Under the winding-symmetry hypotheses for \((d, L, R, T, C, x)\) on a finite connected hopping graph with \(t_e > 0\), the ground-state energy \(E_d\) is \(C^2\) at \(a = 0\), the two-color gap at momentum \(k_L \ell\) satisfies
\begin{equation}\label{eq:winding-bound}
  \Delta\bigl(\mathcal{W}_C(k_L \ell)\bigr) \le \frac{1}{2} k_L^2 E_d''(0),
\end{equation}
and moreover \(\Delta(\mathcal{W}_C(k_L \ell)) = 0\) if \(L \mid \ell\), while \(\Delta(\mathcal{W}_C(k_L \ell)) > 0\) if \(L \nmid \ell\).
\end{theorem}

\begin{proof}[Proof outline]
Uniqueness of \(p\) and of the mean-zero minimizer \(f\) in Theorem~\ref{thm:curvature-formula} forces both \(p\) and \(f\) to be invariant under \(T\) and under all \(C\)-preserving permutations \(R_s\). Consequently, the dressed trial vector \(z_v := p_v \ee^{\ii k_L (X_C(v) + f_v)}\) lies in \(\mathcal{W}_C(k_L \ell)\) with \(\norm{z}^2 = 1\). Because \(d_e = X_C(v_e) - X_C(u_e) + m_e L\) with \(m_e \in \Z\), the factor \(\ee^{\ii k_L m_e L} = 1\) drops out, and~\eqref{eq:ground-transform} together with \(\abs{\ee^{\ii y} - 1}^2 \le y^2\) yields
\[
  \mathcal{H}_{0,0}(z) - E_0 = \sum_{e \in A} c_e \abs{\ee^{\ii k_L(d_e + f_{v_e} - f_{u_e})} - 1}^2
  \le k_L^2 \mathcal{C}_{p, d}(f) = \frac{1}{2} k_L^2 E_d''(0).
\]
If \(L \mid \ell\), then \(\ee^{\ii k_L \ell} = 1\) so \(p \in \mathcal{W}_C(k_L \ell)\) gives gap \(0\). If \(L \nmid \ell\), then \(\ee^{\ii k_L \ell} \neq 1\); compactness of the unit sphere in \(\mathcal{W}_C(k_L \ell)\) combined with simplicity and \(T\)-invariance of \(p\) proves strict positivity \(\Delta(\mathcal{W}_C(k_L \ell)) > 0\).
\end{proof}

Note that the unweighted bound~\eqref{eq:winding-bound} does \emph{not} exclude totally symmetric bosonic states at momentum \(k_L \ell\). Writing \(\mathcal{B}(q)\) for totally symmetric vectors of translation momentum \(q\) and \(\mathcal{S}_i(q)\) for \(i\)-tagged standard vectors of translation momentum \(q\), we record the exact scope of \(\mathcal{W}_C(q)\).

\begin{theorem}[Scope of two-color sectors]\label{thm:single-label}
Let \(R : S_I \to \operatorname{Sym}(V)\) and \(T \in \operatorname{Sym}(V)\).
\begin{enumerate}
  \item Every totally symmetric momentum-\(q\) vector lies in \(\mathcal{W}_C(q)\) for every \(C \subseteq I\), and when \(C = I\) one has \(\mathcal{W}_I(q) = \mathcal{B}(q)\).
  \item If every \(R_s\) carries \(0\) to \(0\), \(R_s T = T R_s\), and both \(\mathcal{B}(q)\) and \(\mathcal{S}_i(q)\) contain nonzero vectors, then for the single-label subset \(C = \{i\}\),
  \begin{equation}\label{eq:single-color-min}
    \Delta\bigl(\mathcal{W}_{\{i\}}(q)\bigr) = \min\bigl\{\Delta(\mathcal{B}(q)),\ \Delta(\mathcal{S}_i(q))\bigr\}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For \(C = \{i\}\), color-preserving permutations are precisely the stabilizer of \(i\). Splitting any \(z \in \mathcal{W}_{\{i\}}(q)\) into its bosonic average \(\bar z\) and remainder \(z - \bar z\) preserves the translation eigenvalue \(\ee^{\ii q}\) (since \(R_s\) commutes with \(T\)), places \(\bar z \in \mathcal{B}(q)\) and \(z - \bar z \in \mathcal{S}_i(q)\), and splits both \(\norm{z}^2\) and \(\mathcal{H}_{0,0}(z)\) orthogonally. Nonemptiness of both sectors gives~\eqref{eq:single-color-min}.
\end{proof}

In particular, when \(\ell = 1\) and both sectors are nonempty, the two-color minimum~\eqref{eq:single-color-min} can be realized inside the bosonic momentum-\(k_L\) sector \(\mathcal{B}(k_L)\) even if the non-symmetric gap \(\Delta(\mathcal{S}_i(k_L))\) is arbitrarily large (for example, when strongly bound pairs move coherently under a single-label twist). As an elementary corollary, on any finite graph with \(L \nmid \ell\), positivity of the gap implies at least one edge has a nonzero phase residual, so \(\abs{\ee^{\ii y} - 1}^2 < y^2\) (\(y \neq 0\)) makes the finite-volume inequality~\eqref{eq:winding-bound} strict.

\subsection{Necessity of per-edge positivity}\label{subsec:signed}

Before turning to purely standard-sector bounds, we verify that strict positivity \(t_e > 0\) on \emph{each individual} transition in Theorem~\ref{thm:winding-lsm} cannot be weakened to positivity of the net zero-flux hopping amplitude after summing parallel paths with distinct winding displacements.

For \(L \ge 3\), define \(b_L := 1 - L\) and \(\lambda_L := b_L^{-2}\). On \(z : \Z/L\Z \to \C\), combine the forward nearest-neighbor ring cost \(C(a, z) := \sum_{x \in \Z/L\Z} \abs{\ee^{\ii a} z(x+1) - z(x)}^2\) (displacement \(+1\)) with a negative-rate parallel route of displacement \(b_L = 1 - L\) (connecting the exact same pairs of sites modulo \(L\)):
\begin{equation}\label{eq:signed-H}
  \mathcal{H}^{\mathrm{sgn}}_{L, a}(z) := C(a, z) - \lambda_L\, C(b_L a, z).
\end{equation}
Write \(E^{\mathrm{sgn}}_L(a) := \inf_{z \neq 0} \mathcal{H}^{\mathrm{sgn}}_{L, a}(z)/\norm{z}^2\) and \(\Delta^{\mathrm{sgn}}_L := \inf_{z(x+1) = \ee^{\ii k_L} z(x)} \mathcal{H}^{\mathrm{sgn}}_{L, 0}(z)/\norm{z}^2\).

\begin{theorem}[Zero-curvature counterexample without per-edge positivity]\label{thm:signed-paths}
For every integer \(L \ge 3\), one has \(0 < \lambda_L < 1\), \(\mathcal{H}^{\mathrm{sgn}}_{L, 0}(z) = (1 - \lambda_L) C(0, z)\) for all \(z\), \(E^{\mathrm{sgn}}_L\) is \(C^2\) at \(a = 0\) with \(E^{\mathrm{sgn}}_L(0) = 0\), and yet
\begin{equation}\label{eq:signed-fail}
  (E^{\mathrm{sgn}}_L)''(0) = 0,
  \qquad
  \Delta^{\mathrm{sgn}}_L = (1 - \lambda_L)\,\Ddisp(k_L) > 0.
\end{equation}
\end{theorem}

\begin{proof}[Proof outline]
In the discrete Fourier basis on \(\Z/L\Z\), the eigenvalue of \(\mathcal{H}^{\mathrm{sgn}}_{L, a}\) at mode \(m\) is \(\Ddisp(a + k_L m) - \lambda_L \Ddisp(b_L a + k_L m)\). Near \(a = 0\), the \(m = 0\) mode strictly minimizes the symbol because \(1 - \lambda_L > 0\), so \(E^{\mathrm{sgn}}_L(a) = \Ddisp(a) - \lambda_L \Ddisp(b_L a)\) in a neighborhood of \(0\). Differentiating twice gives \((E^{\mathrm{sgn}}_L)''(0) = 2(1 - \lambda_L b_L^2) = 0\), whereas at \(a = 0\) the \(m = 1\) mode has strictly positive energy \((1 - \lambda_L)\Ddisp(k_L)\).
\end{proof}

\subsection{Dressed projection weight}\label{subsec:dressed}

To bound the purely standard-sector gap \(\Dst\) (excluding bosonic states) via one-particle twist curvature, we remove translation invariance from the hypotheses and consider an equivariant family of one-particle edge displacements \(d : I \to (A \to \R)\). We say that \((H, R, L, x, d)\) is a \emph{tagged one-particle twist system} if \(L > 0\), \(x_{s(i)}(R_s v) = x_i(v)\), every \(R_s\) carries \(d_i\) to \(d_{s(i)}\), and each \(d_i\) lifts \(x_i\) modulo \(L\).

Identify \(V \to \C\) with \(\ell^2(V)\) carrying the unitary action \((R^{\mathrm{unit}}_s z)(v) = z(R_{s^{-1}} v)\), write \(\mathcal{H}_{\mathrm{st}}(R)\) for its full standard isotypic subspace, and write \(\mathcal{G}_i(R)\) for the \(i\)-tagged standard subspace (vanishing full \(S_I\)-average and invariant under \(\mathrm{Stab}(i)\)). For any positive ground amplitude \(p\) and real phase family \(f : I \to (V \to \R)\), define the dressed one-particle phase waves, centered phases, and dressed standard projection weight
\begin{equation}\label{eq:dressed-defs}
\begin{aligned}
  V_i^{(f)}(v) &:= \ee^{\ii k_L (x_i(v) + f_i(v))},
  \qquad
  \tilde f_i(v) := f_i(v) - \frac{1}{N} \sum_{j \in I} f_j(v), \\
  \pd(f) &:= 1 - \Bigl\lVert p \cdot \frac{1}{N} \sum_{j \in I} V_j^{(f)} \Bigr\rVert^2.
\end{aligned}
\end{equation}
In particular, \(\pbare := \pd(0)\) is the bare standard-projection weight \(1 - S(k_L)/N\).

\begin{theorem}[Dressed twist bound and quantum-metric lower estimate]\label{thm:dressed-twist}
Let \(H\) be a finite connected hopping graph with \(t_e > 0\) and \(N = \abs{I} > 1\).
\begin{enumerate}
  \item If every \(R_s\) carries \(0\) to \(0\) and \(\mathcal{G}_i(R)\) contains a nonzero vector, then \(\Delta(\mathcal{G}_i(R)) = \Delta(\mathcal{H}_{\mathrm{st}}(R))\).
  \item Under the tagged one-particle twist hypotheses for \((H, R, L, x, d)\), there exist a unique positive normalized ground state \(p > 0\) (satisfying \(p(R_s v) = p(v)\)) and an equivariant family of real correctors \(f_i : V \to \R\) (\(f_{s(i)}(R_s v) = f_i(v)\)) such that for every \(i \in I\):
  \begin{itemize}
    \item \(f_i\) satisfies \(\sum_v p_v^2 f_i(v) = 0\), generates the parallel-transport ground branch for \((p, d_i)\), and achieves \(E_{d_i}''(0) = 2 \mathcal{C}_{p, d_i}(f_i)\);
    \item projecting the dressed wave into the standard sector yields \(Q_i(p V_i^{(f)}) = p\bigl(V_i^{(f)} - N^{-1}\sum_j V_j^{(f)}\bigr) \in \mathcal{G}_i(R)\) with squared norm \(\pd(f)\);
    \item the standard-sector gap and dressed weight obey
    \begin{equation}\label{eq:dressed-ineq}
      \pd(f)\,\Delta\bigl(\mathcal{H}_{\mathrm{st}}(R)\bigr) \le \frac{1}{2} k_L^2 E_{d_i}''(0),
    \end{equation}
    \begin{equation}\label{eq:metric-lower}
      \sqrt{\pd(f)} \ge \max\bigl\{0,\ \sqrt{\pbare} - \abs{k_L}\sqrt{g_p(f_i)}\bigr\},
      \qquad
      \sqrt{\pd(f)} \ge \max\bigl\{0,\ \sqrt{\pbare} - \abs{k_L}\sqrt{g_p(\tilde f_i)}\bigr\}.
    \end{equation}
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
Applying Theorem~\ref{thm:curvature-formula} to each \(d_i\) yields \(p\) and unique mean-zero minimizers \(f_i\); symmetry carrying \(d_i \to d_{s(i)}\) forces \(f_{s(i)}(R_s v) = f_i(v)\), making \(V_i^{(f)}\) equivariant. By Theorem~\ref{thm:reynolds} and Theorem~\ref{thm:structure-factor}, \(Q_i(p V_i^{(f)}) = p(V_i^{(f)} - \overline{V^{(f)}})\) lies in \(\mathcal{G}_i(R) \subseteq \mathcal{H}_{\mathrm{st}}(R)\) with squared norm \(\pd(f)\). If \(\pd(f) = 0\) (which occurs automatically whenever \(\mathcal{H}_{\mathrm{st}}(R) = \{0\}\)), then \(0 \cdot \Delta(\mathcal{H}_{\mathrm{st}}(R)) = 0 \le \half k_L^2 E_{d_i}''(0)\) holds unconditionally without invoking nonemptiness of the standard sector. If \(\pd(f) > 0\), then \(Q_i(p V_i^{(f)}) \neq 0\) establishes nonemptiness, giving \(\Delta(\mathcal{G}_i(R)) = \Delta(\mathcal{H}_{\mathrm{st}}(R))\); applying Theorem~\ref{thm:multiplicity} to the ground-energy-shifted nonnegative form \(\mathcal{H}_{0,0}(z) - E_0\norm{z}^2\) gives \(\mathcal{H}_{0,0}(Q_i(p V_i^{(f)})) - E_0\norm{Q_i(p V_i^{(f)})}^2 \le \mathcal{H}_{0,0}(p V_i^{(f)}) - E_0\norm{p V_i^{(f)}}^2\), and combining this with~\eqref{eq:ground-transform} and \(\abs{\ee^{\ii y} - 1}^2 \le y^2\) yields~\eqref{eq:dressed-ineq}. Finally, since \(Q_i\) is an orthogonal contraction,
\[
  \sqrt{\pd(0)} - \sqrt{\pd(f)}
  = \norm{Q_i(p V_i^{(0)})} - \norm{Q_i(p V_i^{(f)})}
  \le \norm{p(V_i^{(0)} - V_i^{(f)})}
  \le \abs{k_L}\sqrt{g_p(f_i)},
\]
giving the first bound in~\eqref{eq:metric-lower}. Because subtracting a label-independent phase \(\bar f(v) = N^{-1}\sum_j f_j(v)\) multiplies \(N^{-1}\sum_j V_j^{(f)}(v)\) by the unit modulus factor \(\ee^{-\ii k_L \bar f(v)}\), \(\pd(\tilde f) = \pd(f)\) identically, yielding the second bound in~\eqref{eq:metric-lower}.
\end{proof}

Notice the exact structural message of~\eqref{eq:dressed-ineq}--\eqref{eq:metric-lower}: whenever \(\liminf \pbare > 0\) and \(k_L^2 g_{AA} \le c\,\pbare\) for a constant \(c < 1\), the dressed weight obeys \(\pd(f) \ge (1 - \sqrt{c})^2 \pbare > 0\) and twist curvature controls \(\Dst\). Conversely, complete collapse \(\pd(f) = 0\) requires \(k_L^2 g_{AA} \ge \pbare\) (and indeed \(k_L^2 g_p(\tilde f_i) \ge \pbare\)); the reverse implication fails in general, even for true mean-zero parallel-transport ground branches. For instance, taking \(N = 2\), \(L = 3\), two exchange-related vertices \(u = (0, 2)\) and \(v = (2, 0)\) with \(D_u = D_v = 2\), and two parallel unit-rate edges \(u \to v\) carrying lifted displacements \(d_1 = (-1, -4)\) and \(d_2 = (1, 4)\) yields the unique mean-zero minimizers \(f_1 = (-5/4, 5/4)\) and \(f_2 = -f_1\); then \(\pbare = 3/4\), \(k_3^2 g_{AA} = k_3^2 g_p(\tilde f_1) = 25\pi^2/36 > \pbare\), and yet \(\pd(f) = 1\). Nevertheless, when \(k_L^2 g_{AA} \ge \pbare\) is reached, \(\pd(f)\) can vanish identically, decoupling \(E''(0)\) from \(\Dst\).

\section{Counterexamples to Curvature-Only Bounds}\label{sec:counterexamples}

We now show that the dressed-weight obstruction in Theorem~\ref{thm:dressed-twist} is not a technical artifact: even on translation-invariant periodic rings with uniform one-body density and \(O(1)\) static structure factor, no universal upper bound on \(\Dst\) in terms of the twist curvature \(a = E''(0)\) can hold. We construct three progressively stronger lattice families, each differentiated at fixed finite volume before sending system size to infinity.

\subsection{Contiguous-block ring models}\label{subsec:seat}

Fix integers \(L \ge N \ge 2\) and let \(d := L - N \ge 0\). Define the configuration space \(\mathcal{X}_{N, L} := (\Z/L\Z) \times S_N\) (with label set \(\Z/N\Z\)). A configuration \(z = (h, p) \in \mathcal{X}_{N, L}\) specifies an origin \(h \in \Z/L\Z\) of a contiguous block of \(N\) seats and a bijection \(p : \Z/N\Z \to \Z/N\Z\) assigning each particle label \(i\) to seat \(p(i) \in \{0, \ldots, N - 1\}\), so particle \(i\) sits at lattice site
\begin{equation}\label{eq:seat-pos}
  x_i(h, p) := h + p(i) \pmod{L}.
\end{equation}
For \(d = 1\) (\(L = N + 1\)), site \(h - 1\) is a single mobile vacancy; for \(d = 0\) (\(L = N\)), \(h\) marks a neutral cut separating seats \(N - 1\) and \(0\). Relabeling acts by \(\rho_g(h, p) = (h, p g)\), collective translation acts by \(\tau(h, p) = (h + 1, p)\), and for \(0 \le n \le N - 2\), adjacent seat swap acts by \(\sigma_n(h, p) = (h, (n, n+1) \cdot p)\). Set the centered seat coordinate \(r_i(h, p) := p(i) - (N - 1)/2\).

With exchange rate \(J\), collective shift rate \(v\), and flux \(a \in \R\) twisting label \(i\), define the quadratic form on \(z : \mathcal{X}_{N, L} \to \C\) by
\begin{equation}\label{eq:seat-H}
  \mathcal{H}^{\mathrm{seat}}_{i, J, v, a}(z)
  := \frac{J}{2} \sum_{n=0}^{N-2} \sum_{y \in \mathcal{X}_{N, L}} \abs{\ee^{\ii a(r_i(\sigma_n y) - r_i(y))} z(\sigma_n y) - z(y)}^2
     + v \sum_{y \in \mathcal{X}_{N, L}} \abs{\ee^{\ii a} z(\tau y) - z(y)}^2.
\end{equation}
Write \(E^{\mathrm{seat}}_{L, i}(J, v, a) := \inf_{z \neq 0} \mathcal{H}^{\mathrm{seat}}_{i, J, v, a}(z)/\norm{z}^2\), let \(\Delta^{\mathrm{seat}}_{L, i}(J, v)\) denote the zero-flux \(i\)-tagged standard gap, and let \(\Omega^{\mathrm{seat}}_{L, i}(a)(y) := \ee^{-\ii a r_i(y)}\) (normalized under the uniform probability measure \(1/\abs{\mathcal{X}_{N, L}}\)). Define the static structure factor at \(k_L\) by \(S_{N, L} := (N \abs{\mathcal{X}_{N, L}})^{-1} \sum_y \abs{\sum_j \ee^{\ii k_L x_j(y)}}^2\) and the quantum metric by \(g_{AA}^{\mathrm{seat}}(L, i) := \abs{\mathcal{X}_{N, L}}^{-1} \norm{\partial_a \Omega^{\mathrm{seat}}_{L, i}(0)}^2\).

\begin{theorem}[Exact spectrum and complete dressed-weight collapse]\label{thm:seat-family}
Let \(1 < N \le L\), \(i \in \Z/N\Z\), \(J \ge 0\), and \(v \ge 0\).
\begin{enumerate}
  \item The form \(\mathcal{H}^{\mathrm{seat}}\) is translation-invariant and permutation-covariant, a vector \(z\) is \(i\)-tagged standard (vanishing full \(S_N\)-average and fixed by \(\mathrm{Stab}(i)\)) if and only if on every fixed-\(h\) slice \(\sum_{p \in S_N} z(h, p) = 0\) and \(z(h, p)\) depends only on \(p(i)\), and \(\Delta^{\mathrm{seat}}_{L, i}(J, v) = \Delta(\mathcal{H}_{\mathrm{st}})\).
  \item For every \(\abs{a} < k_L / 2\), \(\Omega^{\mathrm{seat}}_{L, i}(a)\) attains the ground-state energy (and is the unique twisted ground state up to a complex scalar whenever \(J > 0\) and \(v > 0\)), with exact energy, curvature, parallel-transport tangent, and quantum metric
  \begin{equation}\label{eq:seat-exact}
  \begin{aligned}
    \Delta^{\mathrm{seat}}_{L, i}(J, v) &= J\,\Ddisp\!\left(\frac{\pi}{N}\right),
    &
    E^{\mathrm{seat}}_{L, i}(J, v, a) &= v\,\Ddisp(a), \\
    \partial_a^2 E^{\mathrm{seat}}_{L, i}(J, v, 0) &= 2v,
    &
    g_{AA}^{\mathrm{seat}}(L, i) &= \frac{N^2 - 1}{12}.
  \end{aligned}
  \end{equation}
  \item The dressed wave \(V_j(y) := \ee^{\ii k_L x_j(y)} \ee^{-\ii k_L r_j(y)}\) is independent of the label \(j\), so the dressed standard component \(V_i(y) - N^{-1}\sum_j V_j(y)\) vanishes identically at every configuration (\(\pd = 0\)).
  \item The one-body density of label \(i\) is strictly uniform on \(\Z/L\Z\), and the static structure factor satisfies \(S_{N, N+1} = 1/N\) and \(S_{N, N} = 0\).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For the zero-flux standard gap, each fixed-\(h\) slice reduces to the \(N\)-site open-path Laplacian on the seat position \(p(i) \in \{0, \ldots, N - 1\}\). Even reflection embeds this open path into the \(2N\)-cycle, whose discrete Fourier decomposition proves the sharp lower bound \(J\Ddisp(\pi/N)\), attained by the first cosine mode \(\cos(\pi(p(i) + 1/2)/N)\). Under flux \(a\), the phase \(\Omega^{\mathrm{seat}}_{L, i}(a)(h, p) = \ee^{-\ii a r_i(h, p)}\) cancels every exchange phase factor identically, leaving only the translation term \(v \Ddisp(a)\). For \(\abs{a} < \pi/L\), the \(m = 0\) translation mode strictly minimizes \(\Ddisp(a + k_L m)\), and connectivity of adjacent swaps on \(S_N\) forces uniqueness (for \(J, v > 0\); the formulas for \(\Delta^{\mathrm{seat}}\), \(E^{\mathrm{seat}}\), and \(\partial_a^2 E^{\mathrm{seat}}(0)\) remain valid for all \(J, v \ge 0\)). Because \(x_j(h, p) - r_j(h, p) \equiv h + (N - 1)/2 \pmod{L}\) is independent of \(j\), \(V_j(y)\) is label-independent and its standard projection vanishes identically. Uniform averaging over \(p(i) \in \{0, \ldots, N - 1\}\) yields \(\operatorname{Var}(r_i) = (N^2 - 1)/12\), and summing the occupied-seat phases \(\sum_{s=0}^{N-1} \ee^{\ii k_L (h + s)}\) (which equals \(0\) for \(L = N\) and \(-\ee^{\ii k_L (h - 1)}\) of unit modulus for \(L = N + 1\)) yields \(S_{N, N} = 0\) and \(S_{N, N+1} = 1/N\).
\end{proof}

\subsection{Undecidability from ground-state geometry}\label{subsec:impossibility}

Fix any integer \(d \ge 0\) and form the sequence \(N_n := n + 2\), \(L_n := d + N_n\) (\(n \in \Nat\)). Let \(\Delta_d(n; J, v) := \Delta^{\mathrm{seat}}_{L_n, 0}(J, v)\) and \(a_d(n; J, v) := \partial_a^2 E^{\mathrm{seat}}_{L_n, 0}(J, v, 0)\); for \(J \ge 0\) and \(v > 0\) (so \(a_d = 2v > 0\)), define the gap-to-curvature ratio
\begin{equation}\label{eq:seat-ratio}
  R_d(n; J, v) := \frac{\Delta_d(n; J, v)}{\half k_{L_n}^2 a_d(n; J, v)}.
\end{equation}
For any positive sequences \(J, v : \Nat \to (0, \infty)\), collect all equal-time, geometric, and ground-state twist-branch observables across all sizes into the single data object
\begin{equation}\label{eq:seat-data}
\begin{aligned}
  \mathcal{D}_d(J, v)(n) := \Bigl(&S_{N_n, L_n},\ g_{AA}^{\mathrm{seat}}(L_n, 0),\ a_d(n; J_n, v_n), \\
  &\bigl\{\bigl(\Omega^{\mathrm{seat}}_{L_n, 0}(a),\ E^{\mathrm{seat}}_{L_n, 0}(J_n, v_n, a)\bigr)\bigr\}_{\abs{a} < k_{L_n}/2}\Bigr).
\end{aligned}
\end{equation}
We say that \((J, v)\) satisfies the \emph{asymptotic \(C\)-bound} if there exists a sequence \(\varepsilon_n\) with \(L_n^2 \varepsilon_n \to 0\) such that eventually \(\Delta_d(n; J_n, v_n) \le C k_{L_n}^2 a_d(n; J_n, v_n)/2 + \varepsilon_n\), and that \((J, v)\) has \emph{eventually bounded ratio} if there exists \(C \in \R\) such that eventually \(R_d(n; J_n, v_n) \le C\).

\begin{theorem}[Arbitrary ratio and impossibility of ground-state geometry tests]\label{thm:seat-impossibility}
Fix any integer \(d \ge 0\).
\begin{enumerate}
  \item For every fixed \(J \ge 0\) and \(v > 0\), \(\lim_{n \to \infty} R_d(n; J, v) = J / (4v)\). Consequently, for every constant \(C \in \R\) there exists \(J > 0\) such that for every \(\varepsilon_n\) with \(L_n^2 \varepsilon_n \to 0\), eventually \(C k_{L_n}^2 a_d(n; J, 1)/2 + \varepsilon_n < \Delta_d(n; J, 1)\).
  \item For any positive sequences \(J, J', v : \Nat \to (0, \infty)\), the complete ground-state data coincide identically: \(\mathcal{D}_d(J, v) = \mathcal{D}_d(J', v)\).
  \item \emph{No fixed-constant test:} For every \(C > 0\), there exists no predicate \(\mathcal{P}\) on ground-state data \(\mathcal{D}_d\) such that for all \(J > 0\), \(\mathcal{P}(\mathcal{D}_d(J, 1))\) holds if and only if \((J, 1)\) satisfies the asymptotic \(C\)-bound.
  \item \emph{No ratio-boundedness test:} With the common slow translation rate \(v_n := 1 / N_n\), one has \(\lim_{n \to \infty} R_d(n; 1, v_n) = +\infty\) whereas \(\lim_{n \to \infty} R_d(n; v_n, v_n) = 1/4\). Consequently, there exists no predicate \(\mathcal{P}\) on \(\mathcal{D}_d\) such that for every positive sequence \(J : \Nat \to (0, \infty)\), \(\mathcal{P}(\mathcal{D}_d(J, v))\) holds if and only if \((J, v)\) has eventually bounded ratio.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
By~\eqref{eq:seat-exact}, \(R_d(n; J, v) = \frac{J \Ddisp(\pi/N_n)}{v (2\pi/L_n)^2} \to \frac{J}{4v}\) since \(L_n/N_n \to 1\). Part~(2) holds because neither \(S_{N_n, L_n}\), \(g_{AA}^{\mathrm{seat}}\), \(a_d = 2v_n\), \(\Omega^{\mathrm{seat}}\), nor \(E^{\mathrm{seat}} = v_n \Ddisp(a)\) depends on \(J_n > 0\). For Part~(3), given \(C > 0\), choosing \(J = C\) satisfies the asymptotic \(C\)-bound (since \(C/4 < C\)) while choosing \(J > 4C\) violates it, yet both yield identical data \(\mathcal{D}_d\). For Part~(4), setting \(v_n = 1/N_n\) gives \(R_d(n; 1, v_n) = N_n R_d(n; 1, 1) \to +\infty\) while \(R_d(n; v_n, v_n) = R_d(n; 1, 1) \to 1/4\), again with identical data \(\mathcal{D}_d\).
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.15,0.95) rectangle (9.55,6.35);

  \fill[revfill]
    (1.570,3.715) -- (1.780,3.946) -- (1.990,4.129) -- (2.410,4.405)
    -- (3.250,4.772) -- (4.510,5.121) -- (6.190,5.428) -- (7.870,5.649)
    -- (9.550,5.820) -- (9.550,6.350) -- (1.570,6.350) -- cycle;

  \draw[midgray,densely dotted,line width=0.8pt]
    (1.570,3.466) -- (1.990,4.008) -- (2.830,4.550)
    -- (4.510,5.092) -- (6.190,5.409) -- (9.550,5.808);

  \draw[revink,line width=1.25pt]
    (1.570,3.715) -- (1.780,3.946) -- (1.990,4.129) -- (2.410,4.405)
    -- (3.250,4.772) -- (4.510,5.121) -- (6.190,5.428) -- (7.870,5.649)
    -- (9.550,5.820);
  \foreach \px/\py in {1.570/3.715, 2.410/4.405, 4.510/5.121, 6.190/5.428, 7.870/5.649} {
    \fill[revink] (\px,\py+0.075) -- (\px+0.075,\py) -- (\px,\py-0.075) -- (\px-0.075,\py) -- cycle;
  }

  \draw[pairink!70,densely dashed,line width=0.6pt] (6.274,0.95) -- (6.274,5.42);
  \node[anchor=north,font=\scriptsize,text=pairink,fill=white,inner sep=1.2pt] at (6.274,1.38)
    {\(L = 122\)};

  \draw[stdink,line width=1.15pt]
    (1.570,3.990) -- (1.990,3.912) -- (2.410,3.886) -- (3.250,3.865)
    -- (4.510,3.853) -- (6.190,3.847) -- (7.870,3.843) -- (9.550,3.841);
  \foreach \px/\py in {1.990/3.912, 4.510/3.853, 7.870/3.843} {
    \fill[stdink] (\px,\py) circle (1.8pt);
  }

  \draw[stdink,densely dashed,line width=1.0pt]
    (1.570,2.907) -- (1.990,2.828) -- (2.410,2.802) -- (3.250,2.781)
    -- (4.510,2.770) -- (6.190,2.763) -- (7.870,2.760) -- (9.550,2.758);
  \foreach \px/\py in {1.990/2.828, 4.510/2.770, 7.870/2.760} {
    \draw[stdink,fill=white,line width=0.75pt] (\px-0.055,\py-0.055) rectangle (\px+0.055,\py+0.055);
  }

  \draw[stdink,dash dot,line width=0.95pt]
    (1.570,1.823) -- (1.990,1.745) -- (2.410,1.719) -- (3.250,1.698)
    -- (4.510,1.686) -- (6.190,1.679) -- (7.870,1.676) -- (9.550,1.674);
  \foreach \px/\py in {1.990/1.745, 4.510/1.686, 7.870/1.676} {
    \draw[stdink,fill=white,line width=0.75pt] (\px,\py) circle (1.8pt);
  }

  \node[anchor=north east,font=\scriptsize\bfseries,text=revink] at (9.32,6.18)
    {Obstacle lower bound (\(\rho=1\))};
  \node[anchor=north east,font=\scriptsize,text=subgray] at (9.35,5.16)
    {Asymptotic guide \(L/4\)};
  \draw[midgray,->,line width=0.5pt] (7.60,5.18) -- (7.22,5.52);

  \node[anchor=south east,font=\scriptsize,text=stdink] at (9.40,3.92)
    {\(d=1,\ J=16\) (\(\to 4\))};
  \node[anchor=south east,font=\scriptsize,text=stdink] at (9.40,2.84)
    {\(d=1,\ J=4\) (\(\to 1\))};
  \node[anchor=south east,font=\scriptsize,text=stdink] at (9.40,1.75)
    {\(d=1,\ J=1\) (\(\to 1/4\))};

  \node[anchor=west,font=\scriptsize,text=subgray,align=left] at (1.35,2.24)
    {Identical \((S, g_{AA}, a, \Omega(A), E(A))\)\\[-1pt]for all \(J > 0\) at fixed \(v = 1\)};

  \draw[revink,line width=1.25pt] (1.32,5.68) -- (1.76,5.68);
  \fill[revink] (1.54,5.75) -- (1.61,5.68) -- (1.54,5.61) -- (1.47,5.68) -- cycle;
  \node[anchor=west,font=\scriptsize] at (1.84,5.68) {Obstacle (\(N=L\))};

  \draw[midgray,densely dotted,line width=0.8pt] (1.32,5.34) -- (1.76,5.34);
  \node[anchor=west,font=\scriptsize] at (1.84,5.34) {\(L/4\) guide};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.28,6.26) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.15,0.95) rectangle (9.55,6.35);

\foreach \L/\Ll in {0/0, 40/40, 80/80, 120/120, 160/160, 200/200} {
  \pgfmathsetmacro{\xx}{1.15+0.042*\L}
  \draw[black,line width=0.6pt] (\xx,0.95) -- (\xx,1.08);
  \draw[black,line width=0.6pt] (\xx,6.35) -- (\xx,6.22);
  \node[below=2pt,font=\scriptsize] at (\xx,0.95) {\(\Ll\)};
}
\foreach \L in {20,60,100,140,180} {
  \pgfmathsetmacro{\xx}{1.15+0.042*\L}
  \draw[black,line width=0.45pt] (\xx,0.95) -- (\xx,1.02);
  \draw[black,line width=0.45pt] (\xx,6.35) -- (\xx,6.28);
}
\node[font=\footnotesize] at (5.35,0.24) {Ring circumference \(L\)};

\foreach \p/\pl in {-1/10^{-1}, 0/10^{0}, 1/10^{1}, 2/10^{2}} {
  \pgfmathsetmacro{\yy}{0.95+1.80*(\p+1)}
  \draw[black,line width=0.6pt] (1.15,\yy) -- (1.28,\yy);
  \draw[black,line width=0.6pt] (9.55,\yy) -- (9.42,\yy);
  \node[left=2pt,font=\scriptsize] at (1.15,\yy) {\(\pl\)};
}
\foreach \p in {-1,0,1} {
  \foreach \m in {2,3,4,5,6,7,8,9} {
    \pgfmathsetmacro{\yy}{0.95+1.80*(\p+1+log10(\m))}
    \draw[black,line width=0.4pt] (1.15,\yy) -- (1.22,\yy);
    \draw[black,line width=0.4pt] (9.55,\yy) -- (9.48,\yy);
  }
}
\node[rotate=90,font=\footnotesize] at (0.28,3.65) {Ratio \(\Dst / (\half k_L^2 a)\)};

\node[anchor=north west,font=\footnotesize\bfseries] at (10.08,6.32) {(b)};

\begin{scope}[shift={(12.82,5.02)}]
  \draw[midgray!65,densely dashed,line width=0.7pt] (0,0) circle (0.86);
  \draw[stdink,line width=1.35pt] (116:0.86) arc (116:424:0.86);
  \foreach \ang in {135,180,225,270,315,360,405} {
    \fill[stdink] (\ang:0.86) circle (2.0pt);
  }
  \draw[revink,fill=revfill,line width=1.0pt] (90:0.86) circle (3.0pt);
  \node[anchor=south,font=\scriptsize,text=revink] at (0,0.98) {Vacancy / obstacle (\(h-1\))};
  \draw[revink,->,line width=0.8pt] (73:1.05) arc (73:45:1.05);
  \node[anchor=west,font=\scriptsize,text=revink,align=left] at (0.86,0.52) {rate \(v\)\\[-1.5pt]{\tiny (obstacle:}\\[-2pt]{\tiny \(\forall i,\,p_i\!\neq\!0\))}};
  \draw[stdink,<->,line width=0.7pt] (234:0.64) arc (234:266:0.64);
  \node[anchor=center,font=\scriptsize,text=stdink,align=center] at (0,0.02) {Open-chain\\[-1pt]\(J\) or \(t\)};
  \node[anchor=north,font=\scriptsize,text=subgray] at (0,-0.96) {No wraparound across \(h-1\)};
\end{scope}

\draw[midgray!35,line width=0.45pt] (10.30,3.52) -- (15.55,3.52);

\begin{scope}[shift={(12.82,1.98)}]
  \draw[midgray!55,line width=0.7pt] (0,0) circle (0.86);
  \draw[pairink,line width=2.2pt,opacity=0.35] (125:0.86) arc (125:415:0.86);
  \draw[pairink,line width=1.05pt] (125:0.86) arc (125:415:0.86);
  \draw[revink,densely dotted,line width=1.2pt] (55:0.86) arc (55:125:0.86);
  \foreach \ang in {145,190,230,260,305,350,395} {
    \fill[pairink] (\ang:0.86) circle (1.9pt);
  }
  \fill[pairink] (260:0.70) circle (1.7pt);
  \node[anchor=south,font=\scriptsize,text=revink] at (0,0.96) {Empty arc \(w = \lceil \sqrt{L} \rceil\)};
  \node[anchor=center,font=\scriptsize,text=pairink,align=center] at (0,0.04) {Arc \(A_y\)\\[-1pt]{\tiny \(M=L-w\)}};
  \node[anchor=north,font=\scriptsize,text=subgray] at (0,-0.96) {Layer \((1\!-\!\eta)/(L M^L)\) + \(\eta/L^L\)};
\end{scope}
\end{tikzpicture}
\caption{Failure of curvature-only gap bounds across the three translation-invariant lattice counterexamples. (a)~Gap-to-curvature ratio \(R(L) = \Dst / (\half k_L^2 a)\) versus ring circumference \(L\) (polylines connect discrete integer values of \(L\)). In the single-vacancy contiguous-block model (\(d = 1\), \(v = 1\), blue curves), \(R(L)\) converges to \(J/4\) for arbitrary \(J > 0\) (\(J = 1, 4, 16\) shown) while leaving \((S, g_{AA}, a, \{(\Omega(A), E(A))\}_{\abs{A} < k_L/2})\) strictly unchanged at every \(L\) (Theorem~\ref{thm:seat-impossibility}). In the fixed-rate movable obstacle model at unit density (\(N = L\), \(M = L - 1\)), combining~\eqref{eq:block-bounds} gives the certified lower bound (vermilion solid curve with diamonds, shaded above, valid whenever \(a > 0\); strictly speaking Theorem~\ref{thm:block-density} establishes the cross-multiplied inequality~\eqref{eq:block-fail} directly from \(a \ge 0\)). The gray dotted line \(L/4\) marks the asymptotic lower guide \(\liminf R(L)/L \ge 1/4\) shared by the obstacle model at \(\rho = 1\) and by the pure-particle ring without auxiliary degrees of freedom for \(L \ge 122\) whenever \(a > 0\) (Theorems~\ref{thm:block-density} and~\ref{thm:pure-limit}). (b)~Top: vacancy/obstacle geometry preventing particle wraparound across \(h - 1\) while shifting at rate \(v\) (conditioned on \(p_i \neq 0\) for all \(i\) in the obstacle model). Bottom: covering-arc mixture layer \(A_y\) of length \(M = L - \lceil\sqrt{L}\rceil\) contributing \((1-\eta)/(L M^L)\) per covered configuration plus uniform floor \(\eta/L^L\).}
\label{fig:counterexamples}
\end{figure}

\subsection{Fixed-rate movable obstacle}\label{subsec:block}

In Theorem~\ref{thm:seat-impossibility}(4), driving the gap-to-curvature ratio to \(+\infty\) used a size-dependent rate \(v_n = 1/N_n\). We next eliminate all size-dependent parameters by introducing a movable local obstacle at \emph{fixed} local rates \(t, v > 0\) and arbitrary positive particle density \(\rho > 0\).

For integers \(N \ge 1\) and \(M \ge 1\), set ring length \(L := M + 1\) and configuration space \(\mathcal{X}^{\mathrm{blk}}_{N, M} := (\Z/L\Z) \times (\Z/M\Z)^N\). A state \(x = (h, p)\) places the obstacle at site \(h - 1\) and assigns each label \(i \in \{0, \ldots, N - 1\}\) a relative coordinate \(r_i(x) := p_i \in \{0, \ldots, M - 1\}\) behind the obstacle, with arbitrary multiple occupancy permitted and physical site \(\xi_i(x) := h + p_i \pmod{L}\). Particle hops swap adjacent relative values \(a \leftrightarrow a + 1\) (\(0 \le a \le M - 2\)) at rate \(t/2\) from each endpoint (no hopping across the obstacle); the obstacle advances by one site, \(\mu(h, p) := (h + 1, p - 1)\), at rate \(v\) whenever \(p_i \neq 0\) for all \(i\) (otherwise remaining fixed, \(\mu(h, p) = (h, p)\), as a zero-displacement self-loop). Writing \(V_{N, M} := \abs{\mathcal{X}^{\mathrm{blk}}_{N, M}} = L M^N\) and indexing each transition \(e : u_e \to v_e\), the twisted quadratic form at uniform probability normalization \(\norm{z}_{0}^2 = V_{N, M}^{-1} \sum_x \abs{z(x)}^2\) is
\begin{equation}\label{eq:block-form}
  \mathcal{H}^{\mathrm{blk}}_{t, v, i, a}(z)
  := \frac{1}{V_{N, M}} \sum_{e} w_{t, v}(e) \abs{\ee^{\ii a d_i(e)} z(v_e) - z(u_e)}^2,
\end{equation}
where \(d_i(e) = r_i(v_e) - r_i(u_e)\) on particle hops and \(d_i(e) = 0\) on obstacle moves (so \(d_i(e)\) lifts the physical position modulo \(L\)). Let \(E^{\mathrm{blk}}_{M, t, v, i}(a)\), \(a^{\mathrm{blk}}_{M, t, v, i} := \partial_a^2 E^{\mathrm{blk}}_{M, t, v, i}(0)\), and \(\Delta^{\mathrm{blk}}_{M, t, v, i}\) denote the ground band, curvature, and \(i\)-tagged standard gap, and let \(S^{\mathrm{blk}}_{N, M}\) be the static structure factor at \(k_L\).

\begin{theorem}[Finite-volume structure of the movable obstacle model]\label{thm:block-finite}
Let \(t > 0\), \(v > 0\), \(N > 1\), \(M > 1\), and \(i \in \{0, \ldots, N - 1\}\).
\begin{enumerate}
  \item The form \(\mathcal{H}^{\mathrm{blk}}\) is translation-invariant and permutation-covariant, the configuration graph is connected, every edge displacement \(d_i(e)\) lifts the physical position modulo \(L = M + 1\), the one-body density of every particle is uniform on \(\Z/L\Z\), and the static structure factor is exact:
  \begin{equation}\label{eq:block-sf}
    S^{\mathrm{blk}}_{N, M} = 1 + \frac{N - 1}{M^2}.
  \end{equation}
  \item The zero-flux ground energy is \(0\) with unique (constant) ground state, \(E^{\mathrm{blk}}_{M, t, v, i}\) is \(C^2\) at \(a = 0\), the tagged standard sector is nonempty and matches the full standard-sector gap \(\Delta^{\mathrm{blk}}_{M, t, v, i} = \Delta(\mathcal{H}_{\mathrm{st}})\), and every non-symmetric vector \(z\) satisfies
  \begin{equation}\label{eq:block-bounds}
    t\,\Ddisp\!\left(\frac{\pi}{M}\right)\norm{z}_0^2 \le \mathcal{H}^{\mathrm{blk}}_{t, v, i, 0}(z),
    \qquad
    0 \le a^{\mathrm{blk}}_{M, t, v, i} \le \frac{2t(M - 1)}{N M}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{theorem}[Curvature-bound failure at any fixed positive density]\label{thm:block-density}
Fix arbitrary constants \(t > 0\), \(v > 0\), and \(\rho > 0\). For any sequences \(N_j, M_j \ge 1\) with \(M_j \to \infty\) and \(N_j / (M_j + 1) \to \rho\) (in particular for \(M_n = n + 2\), \(L_n = N_n = n + 3\)),
\begin{equation}\label{eq:block-limits}
  \lim_{j \to \infty} S^{\mathrm{blk}}_{N_j, M_j} = 1,
  \qquad
  \lim_{j \to \infty} a^{\mathrm{blk}}_{M_j, t, v, 0} = 0,
  \qquad
  \liminf_{j \to \infty} (M_j + 1)^2 \Delta^{\mathrm{blk}}_{M_j, t, v, 0} \ge \pi^2 t.
\end{equation}
Consequently, for every real constant \(B \in \R\) and every sequence \(\varepsilon_j\) with \((M_j + 1)^2 \varepsilon_j \to 0\), eventually
\begin{equation}\label{eq:block-fail}
  \frac{B}{2}\, k_{M_j + 1}^2\, a^{\mathrm{blk}}_{M_j, t, v, 0} + \varepsilon_j < \Delta^{\mathrm{blk}}_{M_j, t, v, 0}.
\end{equation}
\end{theorem}

\begin{proof}[Proof outline for Theorems~\ref{thm:block-finite} and~\ref{thm:block-density}]
Connectivity follows by moving all particles into \(\{1, \ldots, M - 1\}\) to free site \(0\) for the obstacle and then advancing the obstacle arbitrarily. Because a non-symmetric vector has vanishing \(S_N\)-average on every fixed-\(h\) fiber, it is orthogonal to constants on the \(N\)-fold product of the \(M\)-site open path; tensor-product variance decomposition together with the open-path spectral gap \(\Ddisp(\pi/M)\) gives the first inequality in~\eqref{eq:block-bounds}. For the curvature upper bound, testing the shared relative phase \(f_i(x) = N^{-1}\sum_{l} r_l(x) - r_i(x)\) in Theorem~\ref{thm:curvature-formula} cancels obstacle shifts identically (\(f_i(\mu(x)) = f_i(x)\)) and reduces every particle hop to a residual \(\pm 1/N\), yielding \(a^{\mathrm{blk}} \le 2t(M - 1)/(NM)\) (Figure~\ref{fig:counterexamples}(a)). Passing to \(M_j \to \infty\) with \(N_j/(M_j + 1) \to \rho > 0\) forces \(a^{\mathrm{blk}} = O(1/M_j) \to 0\) while \((M_j + 1)^2 \Delta^{\mathrm{blk}} \gtrsim \pi^2 t\), establishing the cross-multiplied failure~\eqref{eq:block-fail} directly from \(a^{\mathrm{blk}} \ge 0\).
\end{proof}

\subsection{Pure-particle ring without auxiliary degrees of freedom}\label{subsec:pure}

Both models above still employ an auxiliary coordinate \(h\) tracking a vacancy, cut, or obstacle. Our third construction eliminates all auxiliary degrees of freedom completely, using standard nearest-neighbor unit hopping on the full \(L^L\)-dimensional Hilbert space of \(N = L\) particles on \(\Z/L\Z\) with a translation-invariant, purely occupation-dependent diagonal potential.

For \(n \in \Nat\), set \(L_n := n + 122\), arc gap width \(w_n := \lfloor \sqrt{L_n - 1} \rfloor + 1 = \lceil \sqrt{L_n} \rceil\) (satisfying \((w_n - 1)^2 < L_n \le w_n^2\)), arc length \(M_n := L_n - w_n\), and floor weight \(\eta_n := \ee^{-w_n}\). For any \(x \in (\Z/L\Z)^L\), say that the arc \(A_y = \{y, y + 1, \ldots, y + M - 1\}\) \emph{covers} \(x\) if \((x_i - y) \bmod L < M\) for all \(i\), and define the probability law and positive ground amplitude
\begin{equation}\label{eq:pure-prob}
  \pi_{M, \eta}(x) := \frac{1 - \eta}{L} \sum_{y \in \Z/L\Z} \frac{\mathbf{1}_{\{A_y \text{ covers } x\}}}{M^L} + \frac{\eta}{L^L},
  \qquad
  p_{M, \eta}(x) := \sqrt{\pi_{M, \eta}(x)} > 0.
\end{equation}
Setting the frustration-free diagonal potential \(V_p(x) := p(x)^{-1} \sum_{j=0}^{L-1} (p(x + e_j) + p(x - e_j))\), define the single-particle nearest-neighbor hopping Hamiltonian with flux \(a\) on label \(i\):
\begin{equation}\label{eq:pure-H}
  \mathcal{H}^{\mathrm{pure}}_{p, i, a}(z)
  := \sum_{x \in (\Z/L\Z)^L} V_p(x) \abs{z(x)}^2
     - 2 \sum_{j=0}^{L-1} \sum_{x \in (\Z/L\Z)^L} \operatorname{Re}\bigl(\overline{z(x)}\,\ee^{\ii a \delta_{ij}} z(x + e_j)\bigr).
\end{equation}
Let \(E^{\mathrm{pure}}_{p, i}(a) := \inf_{z \neq 0} \mathcal{H}^{\mathrm{pure}}_{p, i, a}(z)/\norm{z}^2\) denote the twisted ground band, let \(\Delta^{\mathrm{pure}}_{p, i}\) denote the zero-flux \(i\)-tagged standard gap, and set \(p_n := p_{M_n, \eta_n}\), \(a^{\mathrm{pure}}_n := \partial_a^2 E^{\mathrm{pure}}_{p_n, 0}(0)\), \(\Delta^{\mathrm{pure}}_n := \Delta^{\mathrm{pure}}_{p_n, 0}\), and \(S^{\mathrm{pure}}(p) := L^{-1} \sum_x p(x)^2 \abs{\sum_j \ee^{\ii k_L x_j}}^2\).

\begin{theorem}[Finite-size properties of the pure-particle density model]\label{thm:pure-finite}
For every \(n \in \Nat\) (\(L = L_n \ge 122\)) and every \(i \in \{0, \ldots, L - 1\}\):
\begin{enumerate}
  \item \emph{Pure density interaction:} The potential \(V_{p_n}(x)\) depends solely on the site-occupation profile \(n(x)\) (if \(n(x) = n(y)\), then \(V_{p_n}(x) = V_{p_n}(y)\)), is translation-invariant, and makes \(\mathcal{H}^{\mathrm{pure}}_{p_n, i, a}\) translation-invariant and permutation-covariant.
  \item \emph{Ground state and equal-time observables:} The configuration graph is connected, \(p_n > 0\) is the unique (up to a complex scalar) normalized ground state with \(E^{\mathrm{pure}}_{p_n, i}(0) = 0\), \(E^{\mathrm{pure}}_{p_n, i}\) is \(C^2\) at \(a = 0\), the one-body density of label \(i\) is strictly uniform on \(\Z/L\Z\), and \(S^{\mathrm{pure}}(p_n) \le 3\).
  \item \emph{All-non-symmetric spectral gap:} The excluded gap width satisfies \((w_n - 1)^2 < L_n \le w_n^2\), the \(i\)-tagged standard sector is nonempty and matches the full standard-sector gap \(\Delta^{\mathrm{pure}}_{p_n, i} = \Delta(\mathcal{H}_{\mathrm{st}})\), and every non-symmetric vector \(z\) satisfies
  \begin{equation}\label{eq:pure-ns-gap}
    \min\Bigl\{\Ddisp\!\left(\frac{\pi}{M_n}\right),\ \Ddisp\!\left(\frac{2\pi}{L_n}\right)\Bigr\}\norm{z}^2
    \le \mathcal{H}^{\mathrm{pure}}_{p_n, i, 0}(z),
    \qquad
    \Ddisp\!\left(\frac{\pi}{L_n}\right) \le \Delta^{\mathrm{pure}}_{p_n, i}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{theorem}[Asymptotic failure of curvature bounds without auxiliary coordinates]\label{thm:pure-limit}
Along the sequence \(L_n = n + 122 \to \infty\),
\begin{equation}\label{eq:pure-limits}
  \lim_{n \to \infty} a^{\mathrm{pure}}_n = 0,
  \qquad
  \limsup_{n \to \infty} L_n a^{\mathrm{pure}}_n \le 2,
  \qquad
  \liminf_{n \to \infty} L_n^2 \Delta^{\mathrm{pure}}_n \ge \pi^2.
\end{equation}
Consequently, for every real constant \(B \in \R\) and every sequence \(\varepsilon_n\) with \(L_n^2 \varepsilon_n \to 0\), eventually
\begin{equation}\label{eq:pure-fail}
  \frac{B}{2}\, k_{L_n}^2\, a^{\mathrm{pure}}_n + \varepsilon_n < \Delta^{\mathrm{pure}}_n.
\end{equation}
\end{theorem}

\begin{proof}[Proof outline for Theorems~\ref{thm:pure-finite} and~\ref{thm:pure-limit}]
Two configurations with identical site occupations differ by a label permutation, leaving \(\pi_{M, \eta}\) and its hopping-neighbor sum invariant, so \(V_p(x)\) is purely a function of \(n(x)\). Direct averaging over the \(L\) covering layers yields uniform one-body density and \(S^{\mathrm{pure}}(p_n) \le 1 + (L_n - 1) w_n^2 / M_n^2 \le 3\) (using \(3 w_n^2 \le 4 M_n\) for \(L_n \ge 122\)). For the lower bound~\eqref{eq:pure-ns-gap}, writing \(z = p_n u\), each edge weight \(p_n(x) p_n(x')\) dominates the sum of mixture weights over all layers (either \(A_y\) or the uniform floor) containing both \(x\) and \(x'\); since \(u\) has vanishing label average on every layer, combining the \(L\)-fold product open-path gap \(\Ddisp(\pi/M_n)\) on each \(A_y\) with the \(L\)-fold product cycle gap \(\Ddisp(2\pi/L_n)\) on the uniform floor yields~\eqref{eq:pure-ns-gap}.

For the curvature upper bound, select for each \(x\) a covering arc origin \(y(x)\) whenever one exists (and \(y(x) = 0\) otherwise), define relative coordinates \(r_j(x) = (x_j - y(x)) \bmod L_n\), and test \(f_i(x) = L_n^{-1}\sum_j r_j(x) - r_i(x)\) in Theorem~\ref{thm:curvature-formula}. On every transition \(x \to x'\) where both endpoints are covered by origins at cyclic distance \(< w_n\), the common origin shift cancels between \(r_i\) and \(L_n^{-1}\sum_j r_j\), leaving exact edge residual \(1/L_n\) and total contribution at most \(2/L_n\). If both endpoints are covered but their chosen origins lie at distance \(\ge w_n\), the arc intersection contains exactly \(2M_n - L_n\) sites, restricting the number of configurations for fixed origin pair and hopping particle to at most \(M_n(2M_n - L_n)^{L_n - 1}\), whose weight ratio is bounded by \(((2M_n - L_n)/M_n)^{L_n - 1} \le \ee^{-w_n/2} =: \delta_n\). Finally, if either endpoint is uncovered, its probability is \(\eta_n / L_n^{L_n} = \delta_n^2 / L_n^{L_n}\), yielding \(p_n(x) p_n(x') \le \delta_n/L_n^{L_n} + \delta_n(\pi(x) + \pi(x'))/2\). Combining all three regimes gives the explicit finite-\(L\) bound
\begin{equation}\label{eq:pure-curv-explicit}
  0 \le a^{\mathrm{pure}}_n \le \frac{2}{L_n} + 2 L_n (2 + L_n^2)(2 L_n + 1)^2 \ee^{-w_n / 2},
\end{equation}
whose exponential tail vanishes faster than every power of \(L_n^{-1}\), proving~\eqref{eq:pure-limits} and~\eqref{eq:pure-fail}.
\end{proof}

\section{Exact Sector Crossing in Ring Exchange}\label{sec:ring}

We now turn to the second question: when a permutation-invariant lattice Hamiltonian has a totally symmetric ground state, which non-symmetric irreducible representation of \(S_N\) attains the lowest excitation gap \(\Dns\)? On one-dimensional open intervals, the Lieb--Mattis theorem~\cite{LiebMattis1962} locks the minimum in the standard representation \([N-1,1]\), and for interchange Hamiltonians generated purely by nonnegative weighted transpositions, the theorem of Caputo, Liggett, and Richthammer~\cite{Caputo2010} (proving Aldous' spectral gap conjecture) guarantees that the spectral gap is still attained in the standard representation. On periodic rings, by contrast, ferromagnetic ordering of energy levels can fail even in spin-\(1/2\) Heisenberg rings~\cite{SpitzerStarrTran2012}, and adding collective multi-particle ring permutations~\cite{Thouless1965} takes the Hamiltonian outside the transposition-interchange class and induces a sharp crossing of the lowest non-symmetric sector from \([N-1,1]\) into the two-row representation \([N-2,2]\).

\subsection{Site-transposition Hamiltonian}\label{subsec:ring-ham}

Let \(I\) be a finite set of cardinality \(N \ge 4\) (specialized to \(I = \Z/N\Z\) for cyclic rings), and consider the regular representation \(\C^{S_I}\) of unit-occupancy configurations \(p \in S_I\), where \(p(i)\) is the site occupied by particle label \(i\). Right multiplication \((R_g z)(p) := z(p g)\) relabels particles, whereas left multiplication \((L_g z)(p) := z(g p)\) performs a physical permutation of lattice sites.

Given a fixed cyclic permutation \(c \in S_I\) (on \(I = \Z/N\Z\), the one-step shift \(c(x) = x + 1\)), a collective ring-exchange rate \(J > 0\), and an all-to-all pair-exchange rate \(\varepsilon > 0\), define the label-exchange and physical site-exchange quadratic forms by
\begin{equation}\label{eq:ring-H}
\begin{aligned}
  \mathcal{T}(z) &:= \frac{1}{4} \sum_{i, j \in I} \norm{R_{(ij)} z - z}^2,
  \qquad
  \mathcal{T}_{\mathrm{site}}(z) := \frac{1}{4} \sum_{i, j \in I} \norm{L_{(ij)} z - z}^2, \\
  \mathcal{H}^{\mathrm{ring}}_{c, J, \varepsilon}(z) &:= J \norm{L_c z - z}^2 + \varepsilon \mathcal{T}(z).
\end{aligned}
\end{equation}

\begin{proposition}[Equivalence of site exchange and label exchange]\label{prop:ring-site}
For every \(c \in S_I\), \(J > 0\), \(\varepsilon > 0\), and \(z \in \C^{S_I}\),
\begin{equation}\label{eq:site-id}
  \mathcal{H}^{\mathrm{ring}}_{c, J, \varepsilon}(z) = J \norm{L_c z - z}^2 + \varepsilon \mathcal{T}_{\mathrm{site}}(z),
  \qquad
  \mathcal{H}^{\mathrm{ring}}_{c, J, \varepsilon}(R_g z) = \mathcal{H}^{\mathrm{ring}}_{c, J, \varepsilon}(z) \quad (\forall g \in S_I),
\end{equation}
and \(\mathcal{H}^{\mathrm{ring}}_{c, J, \varepsilon}(z) = 0\) if and only if \(z\) is constant on \(S_I\).
\end{proposition}

\begin{proof}[Proof outline]
For every \(p \in S_I\), the bijection \((i, j) \mapsto (p(i), p(j))\) maps \(p (ij) = (p(i)\, p(j)) p\), equating the site-transposition sum \(\mathcal{T}_{\mathrm{site}}(z)\) identically to the label-transposition sum \(\mathcal{T}(z)\). Since transpositions generate \(S_I\) and \(\varepsilon > 0\), vanishing of \(\mathcal{H}^{\mathrm{ring}}\) forces \(z\) to be constant.
\end{proof}

To analyze all non-symmetric invariant subspaces without importing the general representation theory of \(S_N\), we work directly with minimal label supports. A wave function \(z \in \C^{S_I}\) \emph{depends only on} a subset \(S \subseteq I\) if \(z(p) = z(q)\) whenever \(p|_S = q|_S\); it is \emph{harmonic on \(S\)} if for every \(i \in S\),
\begin{equation}\label{eq:harmonic-def}
  \sum_{j \in (S \setminus \{i\})^c} R_{(ij)} z = 0.
\end{equation}
Notice that~\eqref{eq:harmonic-def} automatically forces \(\sum_{p \in S_I} z(p) = 0\) whenever \(S \neq \emptyset\) (non-symmetricity). Define the two basic non-symmetric generator classes:
\begin{itemize}
  \item \(\mathcal{G}_1\) (single-label zero-sum functions): \(\sum_p z(p) = 0\) and \(z\) depends only on \(\{i\}\) for some \(i \in I\);
  \item \(\mathcal{G}_2\) (symmetric harmonic pair functions): there exist distinct \(i, j \in I\) such that \(z\) depends only on \(\{i, j\}\), \(z\) is harmonic on \(\{i, j\}\), and \(R_{(ij)} z = z\).
\end{itemize}
Write \(V_{[N-1,1]} := \operatorname{span}_{\C}(\mathcal{G}_1)\) and \(V_{[N-2,2]} := \operatorname{span}_{\C}(\mathcal{G}_2)\).

\subsection{Two-row harmonic modules}\label{subsec:tworow}

More generally, for any integer \(m \ge 0\), call \(z \in \C^{S_I}\) a \emph{two-row harmonic function of row length \(m\)} if there exists \(S \subseteq I\) with \(\abs{S} = m\) such that \(z\) is harmonic on \(S\) and fixed by every \(g \in S_I\) mapping \(S\) into \(S\) (the setwise stabilizer of \(S\)). Denote by \(\mathcal{O}(z) := \operatorname{span}_{\C}\{R_g z : g \in S_I\}\) the cyclic right-\(S_I\) submodule generated by \(z\), and by \(\mathcal{L}_{\mathrm{tr}}\) twice the complete-transposition Laplacian,
\begin{equation}\label{eq:lap-def}
  (\mathcal{L}_{\mathrm{tr}} z)(p) := \sum_{i, j \in I} \bigl(z(p) - z(p (ij))\bigr),
\end{equation}
so that \(\mathcal{T}(z) = \frac{1}{2}\ip{z}{\mathcal{L}_{\mathrm{tr}} z}\) (since \(\norm{R_{(ij)} z - z}^2 = 2\ip{z}{(1 - R_{(ij)}) z}\) for every self-adjoint involution \(R_{(ij)}\)). The spectrum of \(\mathcal{L}_{\mathrm{tr}}\) is classical and follows from the transposition character-ratio formula used by Diaconis and Shahshahani~\cite{Diaconis1981}; below we derive the required eigenspace identifications directly from minimal supports and harmonic functions without invoking general \(S_N\) character theory. Explicit column-difference generators are given for distinct \(a, b \in I\) and distinct \(a, b, c, d \in I\) by \(\delta_{a, b}(x) := \mathbf{1}_{x = a} - \mathbf{1}_{x = b}\) and
\begin{equation}\label{eq:generators}
  h_{a, b}(p) := \delta_{a, b}(p(a)),
  \qquad
  q_{a, b, c, d}(p) := \delta_{a, b}(p(a))\,\delta_{c, d}(p(c)) + \delta_{c, d}(p(a))\,\delta_{a, b}(p(c)).
\end{equation}

\begin{theorem}[Irreducibility and Laplacian eigenspace identification]\label{thm:ring-irreducible}
Let \(I\) be a finite set with \(N = \abs{I}\).
\begin{enumerate}
  \item \emph{Irreducibility and equivalence:} If \(z, u \in \C^{S_I}\) are nonzero two-row harmonic functions of the same row length \(m\), then \(\mathcal{O}(z)\) is an irreducible right-\(S_I\) submodule, \(\mathcal{O}(z)\) and \(\mathcal{O}(u)\) are equivariantly isomorphic as right-\(S_I\) modules, and every right-\(S_I\) intertwiner \(T\) preserves the two-row harmonic class of row length \(m\).
  \item \emph{Explicit row models and seeds:} A function \(z\) belongs to \(\mathcal{G}_1\) if and only if it is two-row harmonic of row length \(1\), and to \(\mathcal{G}_2\) if and only if it is two-row harmonic of row length \(2\). Moreover, \(h_{a, b} \in \mathcal{G}_1 \setminus \{0\}\) for \(a \neq b\), and \(q_{a, b, c, d} \in \mathcal{G}_2 \setminus \{0\}\) for pairwise distinct \(a, b, c, d\).
  \item \emph{Complete transposition-Laplacian eigenspaces:} Whenever \(N \ge 4\), both \(V_{[N-1,1]}\) and \(V_{[N-2,2]}\) are right-\(S_I\) invariant and coincide with the complete eigenspaces of \(\frac{1}{2}\mathcal{L}_{\mathrm{tr}}\) at eigenvalues \(N\) and \(2(N - 1)\), respectively:
  \begin{equation}\label{eq:full-eigs}
    z \in V_{[N-1,1]} \iff \mathcal{L}_{\mathrm{tr}} z = 2N z,
    \qquad
    z \in V_{[N-2,2]} \iff \mathcal{L}_{\mathrm{tr}} z = 4(N - 1) z.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For a fixed set \(S\) of size \(m\), consider any matrix-coefficient function \(c : S_I \to \C\) that is left-invariant under the setwise stabilizer of \(S\) and right-harmonic on \(S\). Induction on the number of elements of \(S\) moved outside \(S\) shows that if \(c\) vanishes on the setwise stabilizer of \(S\), then \(c \equiv 0\). Consequently, the setwise-stabilizer-fixed subspace inside \(\mathcal{O}(z)\) is one-dimensional (spanned by \(z\)). Group-averaging any linear projection onto a nonzero invariant subspace \(W \le \mathcal{O}(z)\) produces an intertwiner sending \(z\) into \(W\) as a nonzero scalar multiple of \(z\), proving simplicity of \(\mathcal{O}(z)\). Given two nonzero two-row harmonic vectors \(z, u\) of the same row length \(m\), applying a right permutation to \(u\) first aligns its support set with that of \(z\); proving nonvanishing of the averaged transfer operator \(T(x) = \sum_{g \in S_I} \ip{R_g z}{x} R_g u\) on \(z\) and normalizing yields an explicit equivariant isomorphism \(\mathcal{O}(z) \cong \mathcal{O}(u)\). For~\eqref{eq:full-eigs}, every \(z\) depending on \(S\) (\(\abs{S} = m < N\)) and harmonic on \(S\) satisfies the exact exchange splitting
\begin{equation}\label{eq:exchange-split}
  \mathcal{T}(z) = m(N - m + 1)\norm{z}^2 + \frac{1}{4} \sum_{i, j \in S} \norm{R_{(ij)} z - z}^2.
\end{equation}
More directly, harmonicity~\eqref{eq:harmonic-def} (with \(R_{(ii)} = I\)) gives \(\sum_{j \notin S} (1 - R_{(ij)}) z = (N - m + 1) z\) for every \(i \in S\); counting both ordered pairs \((i, j)\) and \((j, i)\) (while transpositions outside \(S\) fix \(z\), and those inside \(S\) fix \(z\) on \(\mathcal{G}_1 \cup \mathcal{G}_2\)) yields \(\mathcal{L}_{\mathrm{tr}} z = 2m(N - m + 1) z\), placing \(V_{[N-1,1]}\) and \(V_{[N-2,2]}\) inside the respective eigenspaces of \(\mathcal{L}_{\mathrm{tr}}\). Conversely, if the right-invariant orthogonal complement of \(V_{[N-1,1]}\) inside \(\ker(\mathcal{L}_{\mathrm{tr}} - 2N)\) (or of \(V_{[N-2,2]}\) inside \(\ker(\mathcal{L}_{\mathrm{tr}} - 4(N - 1))\)) were nonzero, selecting a nonzero vector of minimal support inside that invariant complement would produce a harmonic generator in \(\mathcal{G}_1\) (or \(\mathcal{G}_2\)) lying in the complement, contradicting orthogonality. Hence both spaces exhaust the complete eigenspaces~\eqref{eq:full-eigs}.
\end{proof}

\subsection{Exact crossing boundary}\label{subsec:ring-crossing}

Specialize now to \(I = \Z/N\Z\) with one-step rotation \(c(x) = x + 1\), and denote the variational floor of \(\mathcal{H}^{\mathrm{ring}}_{c, J, \varepsilon}\) on a predicate \(P\) by \(\Delta^{\mathrm{ring}}_N(J, \varepsilon; P)\). Set
\begin{equation}\label{eq:ring-levels}
  E_1(N; J, \varepsilon) := N\varepsilon + J\,\Ddisp(k_N),
  \qquad
  E_2(N; \varepsilon) := 2(N - 1)\varepsilon.
\end{equation}

\begin{theorem}[Exact \({[N-1,1]}\)--\({[N-2,2]}\) crossing and strict exclusion]\label{thm:ring-crossing}
Let \(J > 0\) and \(\varepsilon > 0\).
\begin{enumerate}
  \item For every \(N \ge 4\), the exact spectral floors of the standard, two-row pair, and full non-symmetric sectors are
  \begin{equation}\label{eq:crossing-eqs}
  \begin{aligned}
    \Delta^{\mathrm{ring}}_N(J, \varepsilon; V_{[N-1,1]}) &= E_1(N; J, \varepsilon),
    \qquad
    \Delta^{\mathrm{ring}}_N(J, \varepsilon; V_{[N-2,2]}) = E_2(N; \varepsilon), \\
    \Delta^{\mathrm{ring}}_N(J, \varepsilon; \mathrm{NS}) &= \min\bigl\{E_1(N; J, \varepsilon),\ E_2(N; \varepsilon)\bigr\}.
  \end{aligned}
  \end{equation}
  \item For every \(N \ge 4\), the two sectors obey the exact trichotomy: \(E_1 < E_2 \iff J \Ddisp(k_N) < (N - 2)\varepsilon\), \(E_1 = E_2 \iff J \Ddisp(k_N) = (N - 2)\varepsilon\), and \(E_2 < E_1 \iff (N - 2)\varepsilon < J \Ddisp(k_N)\).
  \item \emph{Strict exclusion outside \(\mathcal{G}_1 \cup \mathcal{G}_2\):} For every \(N \ge 1\), if \(W \subseteq \C^{S_N}\) is any nonzero right-\(S_N\)-invariant non-symmetric subspace containing no nonzero element of \(\mathcal{G}_1 \cup \mathcal{G}_2\) (i.e., \(W \cap (\mathcal{G}_1 \cup \mathcal{G}_2) \subseteq \{0\}\)), then strictly
  \begin{equation}\label{eq:strict-excl}
    E_2(N; \varepsilon) < \Delta^{\mathrm{ring}}_N(J, \varepsilon; W).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
On \(V_{[N-1,1]}\), every function has vanishing sum along every rotation orbit \(r \mapsto L_{c^r} z\), so the discrete Poincar\'e inequality on \(\Z/N\Z\) gives \(\norm{L_c z - z}^2 \ge \Ddisp(k_N)\norm{z}^2\), attained by the single-label Fourier mode \(p \mapsto \ee^{\ii k_N p(0)}\) and yielding \(E_1(N; J, \varepsilon)\). On \(V_{[N-2,2]}\), the rotation-invariant function \(z(p) = (N - 1)(\mathbf{1}_{p(1) - p(0) = 1} + \mathbf{1}_{p(1) - p(0) = -1}) - 2\) lies in \(\mathcal{G}_2 \setminus \{0\}\) with \(L_c z = z\), attaining the lower bound \(E_2(N; \varepsilon)\) with zero rotation penalty.

Now let \(W\) be any nonzero right-invariant non-symmetric subspace, and choose a minimizer \(z \in W \setminus \{0\}\) of the Rayleigh quotient \(\mathcal{H}^{\mathrm{ring}}(z)/\norm{z}^2\) whose support set \(S\) has minimal cardinality \(m\). Because \(\sum_{j \in (S \setminus \{i\})^c} R_{(ij)} z\) lies in the same minimizing subspace of \(W\) yet depends only on \(S \setminus \{i\}\), minimality of \(m\) forces \(z\) to be harmonic on \(S\). If \(m = 1\), then \(z \in \mathcal{G}_1\) and \(\mathcal{H}^{\mathrm{ring}}(z) \ge E_1 \norm{z}^2\). If \(2 \le m < N\),~\eqref{eq:exchange-split} gives \(\mathcal{T}(z) \ge m(N - m + 1)\norm{z}^2 \ge 2(N - 1)\norm{z}^2\) since \(m(N - m + 1) - 2(N - 1) = (m - 2)(N - m - 1) \ge 0\). The only boundary case with equality in the first factor besides \(m = 2\) is \(m = N - 1 > 2\): there \(S^c = \{k\}\) is a singleton, so harmonicity forces \(R_{(ik)} z = -z\) for every \(i \in S\); if the internal term in~\eqref{eq:exchange-split} vanished (\(R_{(ij)} z = z\) for \(i, j \in S\)), then conjugating \((ij) = (ik)(jk)(ik)\) would yield \(z = -z\), a contradiction. Thus \(\mathcal{T}(z) = 2(N - 1)\norm{z}^2\) occurs if and only if \(z \in \mathcal{G}_2\), proving both the global non-symmetric minimum in~\eqref{eq:crossing-eqs} and the strict inequality~\eqref{eq:strict-excl}.
\end{proof}

At \(N = 4\), \(k_4 = \pi/2\) gives \(\Ddisp(k_4) = 2\), so the exact crossing boundary is \(J/\varepsilon = 1\) (Figure~\ref{fig:reversal}(a)). Using the central transposition sum \(K = \sum_{0 \le a < b \le 3} R_{(ab)}\) on \(S_4\), whose eigenvalues \(6, 2, 0, -2, -6\) uniquely distinguish the five irreducible representations \([4], [3,1], [2,2], [2,1,1], [1^4]\), we obtain all five exact floors.

\begin{theorem}[Exact four-site switch and all five \(S_4\) floors]\label{thm:ring-four}
For \(N = 4\):
\begin{enumerate}
  \item At \((J, \varepsilon) = (3, 1)\), \(\Delta^{\mathrm{ring}}_4(3, 1; V_{[3,1]}) = 10\) and \(\Delta^{\mathrm{ring}}_4(3, 1; V_{[2,2]}) = \Delta^{\mathrm{ring}}_4(3, 1; \mathrm{NS}) = 6\); across \(J = 1/2, 1, 3\) with \(\varepsilon = 1\), the lowest non-symmetric floor switches as \(\Delta^{\mathrm{ring}}_4(1/2, 1; \mathrm{NS}) = 5\) (in \([3,1]\)), \(\Delta^{\mathrm{ring}}_4(1, 1; \mathrm{NS}) = 6\) (exact tie), and \(\Delta^{\mathrm{ring}}_4(3, 1; \mathrm{NS}) = 6\) (in \([2,2]\)).
  \item At \((J, \varepsilon) = (3, 1)\), the exact floors of \(\mathcal{H}^{\mathrm{ring}}_{c, 3, 1}\) on the five \(K\)-eigenspaces \(a \in \{6, 2, 0, -2, -6\}\) (corresponding to \([4], [3,1], [2,2], [2,1,1], [1^4]\)) are respectively
  \begin{equation}\label{eq:five-floors}
    E_{[4]} = 0, \qquad E_{[3,1]} = 10, \qquad E_{[2,2]} = 6, \qquad E_{[2,1,1]} = 8, \qquad E_{[1^4]} = 24.
  \end{equation}
\end{enumerate}
\end{theorem}

\section{Sector Reversal in the Repulsive Bose--Hubbard Ring}\label{sec:bh}

The crossing in Section~\ref{sec:ring} used an explicit collective ring-exchange term \(J \norm{L_c z - z}^2\). In fact, no explicit ring-exchange term is needed: ordinary single-particle nearest-neighbor hopping combined with strong on-site repulsion in the standard Bose--Hubbard model~\cite{Fisher1989} already generates effective cyclic-order dynamics that reverses the lowest non-symmetric sector from the two-row standard representation \([3,1]\) to the three-row representation \([2,1,1]\).

\subsection{\(S_4\) sector decomposition}\label{subsec:bh-decomp}

Consider \(N = 4\) particles (\(I = \{0, 1, 2, 3\}\)) on a five-site periodic ring \(\Lambda = \Z/5\Z\), with full configuration space \(X = \Lambda^4\) of cardinality \(5^4 = 625\). Write \(n_a(x) := \sum_{i=0}^3 \mathbf{1}_{x_i = a}\) for the occupation of site \(a \in \Z/5\Z\), and let \(A\) denote the nearest-neighbor hopping adjacency operator summing all eight single-particle steps \((A z)(x) = \sum_{i=0}^3 (z(x + e_i) + z(x - e_i))\). For any interaction strength \(U \in \R\), the Bose--Hubbard energy quadratic form on \(z : X \to \C\) is
\begin{equation}\label{eq:bh-H}
\begin{aligned}
  \mathcal{H}^{\mathrm{BH}}_U(z)
  &:= U \sum_{x \in X} n_{\mathrm{pair}}(x) \abs{z(x)}^2 - \operatorname{Re}\ip{z}{A z}, \\
  n_{\mathrm{pair}}(x)
  &:= \sum_{0 \le i < j \le 3} \mathbf{1}_{x_i = x_j}
   = \sum_{a \in \Z/5\Z} \binom{n_a(x)}{2}.
\end{aligned}
\end{equation}
Define the central transposition sum \((K z)(x) := \sum_{0 \le i < j \le 3} z(x \circ (ij))\). For the five irreducible representations of \(S_4\) indexed by \(j \in \{0, 1, 2, 3, 4\}\) in the order \([4], [3,1], [2,2], [2,1,1], [1^4]\), let their dimensions be \(d = (1, 3, 2, 3, 1)\), their \(K\)-eigenvalues (contents) be \(c = (6, 2, 0, -2, -6)\), and their characters \(\chi_j(g)\) be expressed in terms of the fixed-point count \(f(g) = \abs{\{i : g(i) = i\}}\), unordered fixed-pair count \(f_2(g)\), and permutation sign \(\operatorname{sgn}(g)\) as
\begin{equation}\label{eq:s4-chars}
\begin{aligned}
  \chi_0(g) &= 1, & \chi_1(g) &= f(g) - 1, & \chi_2(g) &= f_2(g) - f(g), \\
  \chi_3(g) &= \operatorname{sgn}(g)\,\chi_1(g), & \chi_4(g) &= \operatorname{sgn}(g), & &
\end{aligned}
\end{equation}
with central projections \((P_j z)(x) := \frac{d_j}{24} \sum_{g \in S_4} \chi_j(g)\, z(x \circ g)\). Let \(E_{\mathrm{gs}}^{\mathrm{BH}}(U) := \inf_{z \neq 0} \mathcal{H}^{\mathrm{BH}}_U(z)/\norm{z}^2\) denote the global ground-state energy, \(E^{\mathrm{BH}}_{\mathrm{ns}}(U) := \inf_{\sum_{g \in S_4} z(\cdot \circ g) = 0} \mathcal{H}^{\mathrm{BH}}_U(z)/\norm{z}^2\) the non-symmetric floor, and \(E^{\mathrm{BH}}_a(U) := \inf_{K z = a z} \mathcal{H}^{\mathrm{BH}}_U(z)/\norm{z}^2\) the \(K = a\) sector floor (so \(E^{\mathrm{BH}}_0(U)\) denotes the \([2,2]\) sector floor).

\begin{theorem}[Ground-state simplicity and complete \(S_4\) sector identification]\label{thm:bh-decomposition}
For every finite real coupling \(U \in \R\):
\begin{enumerate}
  \item \emph{Pair-counting identity:} For every \(x \in X\), \(n_{\mathrm{pair}}(x) = \sum_{a \in \Z/5\Z} \binom{n_a(x)}{2}\).
  \item \emph{Unique positive symmetric ground state:} There exists a strictly positive normalized amplitude \(p : X \to (0, \infty)\) invariant under \(S_4\) and ring translations such that \(\mathcal{H}^{\mathrm{BH}}_U(p) = E_{\mathrm{gs}}^{\mathrm{BH}}(U)\), every minimizer of the Rayleigh quotient \(\mathcal{H}^{\mathrm{BH}}_U(z)/\norm{z}^2\) is a scalar multiple of \(p\), and
  \begin{equation}\label{eq:bh-ref}
    E^{\mathrm{BH}}_6(U) = E_{\mathrm{gs}}^{\mathrm{BH}}(U) < E^{\mathrm{BH}}_{\mathrm{ns}}(U),
    \qquad
    E_{\mathrm{gs}}^{\mathrm{BH}}(0) = -8.
  \end{equation}
  \item \emph{Orthogonal sector decomposition:} The five characters~\eqref{eq:s4-chars} satisfy \(\sum_{g \in S_4} \chi_i(g)\chi_j(g) = 24 \delta_{ij}\), the operators \(P_j\) form a complete orthogonal resolution \(P_i P_j = \delta_{ij} P_j\) with \(\sum_{j=0}^4 P_j z = z\), \(P_0 z = 0 \iff \sum_g z(\cdot \circ g) = 0\), \(\norm{z}^2 = \sum_j \norm{P_j z}^2\), \(\mathcal{H}^{\mathrm{BH}}_U(z) = \sum_j \mathcal{H}^{\mathrm{BH}}_U(P_j z)\), and for every \(j\) the \(K\)-eigenspace \(K z = c_j z\) is nonempty and equals \(\mathrm{ran}\,P_j\).
  \item \emph{Orbitwise representation classification:} Defining \(u_x \in \C^{S_4}\) by \(u_x(g) := z(x \circ g) \in \C\) for each \(x \in X\) (including all \(505\) colliding configurations),
  \begin{equation}\label{eq:bh-orbit-types}
  \begin{aligned}
    K z = 6 z &\iff \forall x,\ u_x \text{ is constant } ([4]), \\
    K z = 2 z &\iff \forall x,\ u_x \in V_{[3,1]}, \\
    K z = 0 &\iff \forall x,\ u_x \in V_{[2,2]}, \\
    K z = -2 z &\iff \forall x,\ \operatorname{sgn} \cdot u_x \in V_{[3,1]} \text{ (i.e., } [2,1,1]\text{)}, \\
    K z = -6 z &\iff \forall x,\ \operatorname{sgn} \cdot u_x \text{ is constant } ([1^4]).
  \end{aligned}
  \end{equation}
\end{enumerate}
\end{theorem}

\subsection{Strong-repulsion reversal to \([2,1,1]\)}\label{subsec:bh-reversal}

At \(U = 0\), the Hamiltonian describes four noninteracting bosons on the five-site ring: the antisymmetrized single-mode difference \(z(x) = \ee^{\ii k_5 x_0} - \ee^{\ii k_5 x_1}\) lies strictly inside the standard sector \([3,1]\) (\(K = 2\)) with energy \(-8 + \Ddisp(2\pi/5)\), matching the product-space variance lower bound on all non-symmetric states. At strong repulsion \(U = 1000\), however, the three-row sector \([2,1,1]\) drops strictly below every other non-symmetric representation.

\begin{theorem}[Free-boson ordering and exact reversal at \(U = 1000\)]\label{thm:bh-inversion}
For the four-particle five-site Bose--Hubbard ring~\eqref{eq:bh-H}:
\begin{enumerate}
  \item \emph{Zero interaction (\(U = 0\)):} The lowest non-symmetric energy is attained in the standard representation \([3,1]\) (\(K = 2\)):
  \begin{equation}\label{eq:bh-u0}
    E^{\mathrm{BH}}_{\mathrm{ns}}(0) = E^{\mathrm{BH}}_2(0) = -8 + \Ddisp\!\left(\frac{2\pi}{5}\right).
  \end{equation}
  \item \emph{Strong repulsion (\(U = 1000\)):} The three-row representation \([2,1,1]\) (\(K = -2\)) is the unique lowest non-symmetric representation, separated strictly from all other non-symmetric sectors by the exact rational inequalities
  \begin{equation}\label{eq:bh-u1000}
  \begin{aligned}
    E^{\mathrm{BH}}_{\mathrm{ns}}(1000) &= E^{\mathrm{BH}}_{-2}(1000) < -\frac{2006}{1000} < E^{\mathrm{BH}}_0(1000) \le -2 \\
    &< -\frac{198}{100} < \min\bigl\{E^{\mathrm{BH}}_2(1000),\ E^{\mathrm{BH}}_{-6}(1000)\bigr\}.
  \end{aligned}
  \end{equation}
\end{enumerate}
\end{theorem}

Subtracting the common ground-state energy \(E_{\mathrm{gs}}^{\mathrm{BH}}(1000) < E^{\mathrm{BH}}_{\mathrm{ns}}(1000)\) from~\eqref{eq:bh-u1000} yields the identical strict ordering of excitation gaps above the symmetric ground state. Note that uniqueness in~\eqref{eq:bh-u1000} refers to the lowest irreducible representation type \([2,1,1]\) rather than non-degeneracy of eigenstates.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.10,0.95) rectangle (8.30,6.25);


  \fill[pairfill]
    (1.427,1.076) -- (2.245,1.224) -- (3.064,1.455) -- (3.882,1.788)
    -- (4.700,2.243) -- (5.518,2.838) -- (6.336,3.593) -- (7.155,4.527)
    -- (7.973,5.660) -- (7.973,6.250) -- (1.427,6.250) -- cycle;

  \fill[stdfill]
    (1.427,0.950) -- (7.973,0.950) -- (7.973,5.660) -- (7.155,4.527)
    -- (6.336,3.593) -- (5.518,2.838) -- (4.700,2.243) -- (3.882,1.788)
    -- (3.064,1.455) -- (2.245,1.224) -- (1.427,1.076) -- cycle;

  \draw[midgray!70,densely dotted,line width=0.6pt] (1.427,0.95) -- (1.427,6.25);

  \draw[revink,line width=1.3pt]
    (1.427,1.076) -- (2.245,1.224) -- (3.064,1.455) -- (3.882,1.788)
    -- (4.700,2.243) -- (5.518,2.838) -- (6.336,3.593) -- (7.155,4.527)
    -- (7.973,5.660);
  \foreach \px/\py in {1.427/1.076, 2.245/1.224, 3.064/1.455, 3.882/1.788,
      4.700/2.243, 5.518/2.838, 6.336/3.593, 7.155/4.527, 7.973/5.660} {
    \fill[revink] (\px,\py) circle (1.9pt);
  }

  \draw[pairink,fill=white,line width=0.85pt] (1.427,1.329) circle (2.1pt);
  \draw[pairink,->,line width=0.55pt] (2.40,2.25) -- (1.50,1.40);
  \node[anchor=south west,font=\scriptsize,text=pairink,align=left] at (1.78,2.24)
    {\(N=4,\ J=3,\ \varepsilon=1\)\\[-1pt]\(E=(0,10,6,8,24)\)};

  \node[anchor=west,font=\scriptsize\bfseries,text=pairink] at (1.72,5.32)
    {Two-row \([N-2, 2]\) lowest};
  \node[anchor=west,font=\scriptsize,text=pairink] at (1.72,4.94)
    {\(\Dns = 2(N-1)\varepsilon\)};

  \node[anchor=east,font=\scriptsize\bfseries,text=stdink] at (7.90,1.66)
    {Standard \([N-1, 1]\) lowest};
  \node[anchor=east,font=\scriptsize,text=stdink] at (7.90,1.28)
    {\(\Dns = N\varepsilon + J\Ddisp(k_N)\)};

  \node[anchor=south east,font=\scriptsize,text=revink,rotate=48] at (7.38,5.15)
    {\(J_c/\varepsilon = (N-2)/\Ddisp(k_N)\)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.22,6.17) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.10,0.95) rectangle (8.30,6.25);
\foreach \N in {4,5,6,7,8,9,10,11,12} {
  \pgfmathsetmacro{\xx}{1.10+0.81818*(\N-3.6)}
  \draw[black,line width=0.6pt] (\xx,0.95) -- (\xx,1.08);
  \draw[black,line width=0.6pt] (\xx,6.25) -- (\xx,6.12);
  \node[below=2pt,font=\scriptsize] at (\xx,0.95) {\(\N\)};
}
\node[font=\footnotesize] at (4.70,0.20) {Particle / site count \(N\)};

\foreach \r in {0,10,20,30,40} {
  \pgfmathsetmacro{\yy}{0.95+0.12619*\r}
  \draw[black,line width=0.6pt] (1.10,\yy) -- (1.23,\yy);
  \draw[black,line width=0.6pt] (8.30,\yy) -- (8.17,\yy);
  \node[left=2pt,font=\scriptsize] at (1.10,\yy) {\(\r\)};
}
\foreach \r in {5,15,25,35} {
  \pgfmathsetmacro{\yy}{0.95+0.12619*\r}
  \draw[black,line width=0.45pt] (1.10,\yy) -- (1.17,\yy);
  \draw[black,line width=0.45pt] (8.30,\yy) -- (8.23,\yy);
}
\node[rotate=90,font=\footnotesize] at (0.34,3.60) {Ring-to-pair exchange ratio \(J/\varepsilon\)};

\begin{scope}
  \clip (9.85,0.95) rectangle (15.65,6.25);

  \draw[revink!75,densely dashed,line width=0.7pt] (9.85,1.613) -- (15.65,1.613);
  \draw[midgray,dotted,line width=0.7pt] (9.85,2.275) -- (15.65,2.275);
  \draw[stdink!75,densely dashed,line width=0.7pt] (9.85,4.483) -- (15.65,4.483);

  \node[anchor=south east,font=\scriptsize,text=revink] at (15.55,1.64) {\(-2.006\)};
  \node[anchor=south east,font=\scriptsize,text=subgray] at (15.55,2.30) {\(-2.000\)};
  \node[anchor=north west,font=\scriptsize,text=stdink] at (9.98,4.45) {\(-1.980\)};

  \fill[revfill] (10.30,0.95) rectangle (11.00,1.401);
  \draw[revink,line width=1.6pt] (10.22,1.401) -- (11.08,1.401);
  \draw[revink,->,line width=0.9pt] (10.65,1.401) -- (10.65,1.02);
  \node[anchor=south,font=\scriptsize\bfseries,text=revink] at (10.65,1.66) {Lowest};

  \fill[pairfill] (11.70,1.624) rectangle (12.40,2.275);
  \draw[pairink,line width=1.1pt] (11.70,1.624) rectangle (12.40,2.275);
  \draw[pairink,line width=1.5pt] (11.62,2.275) -- (12.48,2.275);
  \draw[pairink,line width=1.5pt] (11.62,1.624) -- (12.48,1.624);

  \fill[stdfill] (13.10,5.588) rectangle (13.80,6.25);
  \draw[stdink,line width=1.6pt] (13.02,5.588) -- (13.88,5.588);
  \draw[stdink,->,line width=0.9pt] (13.45,5.588) -- (13.45,6.12);
  \node[anchor=north,font=\scriptsize,text=stdink,align=center] at (13.45,5.50)
    {\(\ge -1.97\)\\[-1pt](lowest at \(U\!=\!0\))};

  \fill[stdfill] (14.50,5.588) rectangle (15.20,6.25);
  \draw[stdink,line width=1.6pt] (14.42,5.588) -- (15.28,5.588);
  \draw[stdink,->,line width=0.9pt] (14.85,5.588) -- (14.85,6.12);

  \def\ysq{0.14}
  \begin{scope}[shift={(10.51,3.45)}]
    \draw[revink,fill=revfill,line width=0.5pt] (0,2*\ysq) rectangle (\ysq,3*\ysq);
    \draw[revink,fill=revfill,line width=0.5pt] (\ysq,2*\ysq) rectangle (2*\ysq,3*\ysq);
    \draw[revink,fill=revfill,line width=0.5pt] (0,\ysq) rectangle (\ysq,2*\ysq);
    \draw[revink,fill=revfill,line width=0.5pt] (0,0) rectangle (\ysq,\ysq);
  \end{scope}
  \begin{scope}[shift={(11.91,3.52)}]
    \draw[pairink,fill=pairfill,line width=0.5pt] (0,\ysq) rectangle (\ysq,2*\ysq);
    \draw[pairink,fill=pairfill,line width=0.5pt] (\ysq,\ysq) rectangle (2*\ysq,2*\ysq);
    \draw[pairink,fill=pairfill,line width=0.5pt] (0,0) rectangle (\ysq,\ysq);
    \draw[pairink,fill=pairfill,line width=0.5pt] (\ysq,0) rectangle (2*\ysq,\ysq);
  \end{scope}
  \begin{scope}[shift={(13.24,3.52)}]
    \draw[stdink,fill=stdfill,line width=0.5pt] (0,\ysq) rectangle (\ysq,2*\ysq);
    \draw[stdink,fill=stdfill,line width=0.5pt] (\ysq,\ysq) rectangle (2*\ysq,2*\ysq);
    \draw[stdink,fill=stdfill,line width=0.5pt] (2*\ysq,\ysq) rectangle (3*\ysq,2*\ysq);
    \draw[stdink,fill=stdfill,line width=0.5pt] (0,0) rectangle (\ysq,\ysq);
  \end{scope}
  \begin{scope}[shift={(14.78,3.38)}]
    \draw[stdink,fill=stdfill,line width=0.5pt] (0,3*\ysq) rectangle (\ysq,4*\ysq);
    \draw[stdink,fill=stdfill,line width=0.5pt] (0,2*\ysq) rectangle (\ysq,3*\ysq);
    \draw[stdink,fill=stdfill,line width=0.5pt] (0,\ysq) rectangle (\ysq,2*\ysq);
    \draw[stdink,fill=stdfill,line width=0.5pt] (0,0) rectangle (\ysq,\ysq);
  \end{scope}

  \node[anchor=north west,font=\footnotesize\bfseries] at (9.97,6.17) {(b)};
  \node[anchor=north west,font=\scriptsize,text=subgray] at (10.55,6.14) {\(U = 1000\)};
\end{scope}

\draw[black,line width=0.7pt] (9.85,0.95) rectangle (15.65,6.25);

\foreach \xx/\lbl in {10.65/{[2,1,1]}, 12.05/{[2,2]}, 13.45/{[3,1]}, 14.85/{[1^4]}} {
  \draw[black,line width=0.6pt] (\xx,0.95) -- (\xx,1.08);
  \draw[black,line width=0.6pt] (\xx,6.25) -- (\xx,6.12);
  \node[below=2pt,font=\scriptsize] at (\xx,0.95) {\(\lbl\)};
}
\node[font=\footnotesize] at (12.75,0.20) {Non-symmetric \(S_4\) sector};

\foreach \E/\El in {-2.01/-2.01, -2.00/-2.00, -1.99/-1.99, -1.98/-1.98, -1.97/-1.97} {
  \pgfmathsetmacro{\yy}{0.95+110.4167*(\E+2.012)}
  \draw[black,line width=0.6pt] (9.85,\yy) -- (9.98,\yy);
  \draw[black,line width=0.6pt] (15.65,\yy) -- (15.52,\yy);
  \node[left=2pt,font=\scriptsize] at (9.85,\yy) {\(\El\)};
}
\foreach \E in {-2.005, -1.995, -1.985, -1.975} {
  \pgfmathsetmacro{\yy}{0.95+110.4167*(\E+2.012)}
  \draw[black,line width=0.45pt] (9.85,\yy) -- (9.92,\yy);
  \draw[black,line width=0.45pt] (15.65,\yy) -- (15.58,\yy);
}
\node[rotate=90,font=\footnotesize] at (8.68,3.60) {Absolute sector energy \(E\)};
\end{tikzpicture}
\caption{Exact representation crossing and Bose--Hubbard sector reversal on periodic rings. (a)~Lowest non-symmetric representation in the unit-occupancy \(N\)-site ring-exchange model (\(N \ge 4\)): the exact crossing boundary \(J_c(N)/\varepsilon = (N - 2)/\Ddisp(k_N)\) (vermilion solid polyline connecting discrete integer dots) separates the standard sector \([N-1,1]\) (blue) from the two-row sector \([N-2,2]\) (purple), while every nonzero right-invariant non-symmetric subspace disjoint from \(\mathcal{G}_1 \cup \mathcal{G}_2\) lies strictly above \(2(N - 1)\varepsilon\) (Theorem~\ref{thm:ring-crossing}); the open circle highlights the fully solved point \(N = 4, J = 3, \varepsilon = 1\) with floors \((0, 10, 6, 8, 24)\) (Theorem~\ref{thm:ring-four}). (b)~Certified absolute-energy enclosures for all four non-symmetric \(S_4\) sectors in the four-particle five-site repulsive Bose--Hubbard ring at \(U = 1000\) (Theorem~\ref{thm:bh-inversion}), showing strict reversal from the \(U = 0\) standard minimum \([3,1]\) to the three-row spatial representation \([2,1,1]\) (shaded regions and arrows indicate the proved upper bound \(\le -27888/13889 < -2.006\) for \([2,1,1]\), two-sided enclosure \([-2.0059, -2.000]\) for \([2,2]\), and lower bound \(\ge -1.97 > -1.98\) for \([3,1]\) and \([1^4]\)).}
\label{fig:reversal}
\end{figure}

\subsection{Collision-free twenty-cycles}\label{subsec:bh-proof}

We summarize the exact algebraic mechanism proving Theorem~\ref{thm:bh-inversion}(2) without numerical diagonalization or perturbation theory.

Partition the \(625\) configurations of \(X = (\Z/5\Z)^4\) into the \(120\) \emph{collision-free} configurations (\(n_{\mathrm{pair}}(x) = 0\), four particles at distinct sites leaving one vacancy) and the \(505\) \emph{colliding} configurations (\(n_{\mathrm{pair}}(x) \ge 1\)). Let \(P\) project onto the \(120\)-dimensional collision-free subspace and \(R = I - P\) onto the \(505\)-dimensional colliding subspace, and define the collision-coupling operator \(B := R A P\).

\paragraph{1. Six twenty-cycles.}
Under nearest-neighbor hopping inside the collision-free subspace, only the two particles adjacent to the single vacancy can hop without colliding. Stepping the vacancy around the five-site ring shifts the cyclic seating order by one notch per revolution and returns to the exact starting configuration after \(4 \times 5 = 20\) steps. Thus the collision-free hopping graph splits into six disjoint \(20\)-cycles (indexed by the \(3! = 6\) cyclic orders of four labels), each regular of degree \(2\). The role of cyclic label order in the hard-core limit has been identified in studies of spinful bosonic rings~\cite{Kesharpu2022}; here we resolve the resulting degeneracy at finite repulsion \(U = 1000\) through an exact sector-dependent Schur-complement separation. On the other hand, counting all two-step paths from any collision-free state \(x\) into a colliding state and back into the collision-free subspace yields exactly \(16\) return paths per vertex, giving the global bound \(\norm{B u}^2 \le 16\norm{u}^2\).

\paragraph{2. Cycle-constant Gram identity.}
Let \(P_{\mathrm{f}}\) denote the orthogonal projection onto the \(6\)-dimensional subspace of \(20\)-cycle-constant states inside \(\mathrm{ran}\,P\), and split every collision-free component \(u = P z\) orthogonally as \(u = u_0 + u_1\) with \(u_0 = P_{\mathrm{f}} u\) and \(u_1 = (P - P_{\mathrm{f}}) u\). Because the lowest nonzero eigenvalue on a \(20\)-cycle satisfies \(\Ddisp(2\pi/20) = 2(1 - \cos(\pi/10)) > 9/100\), the intra-subspace hopping energy obeys
\begin{equation}\label{eq:bh-cycle-bound}
  -\operatorname{Re}\ip{u}{A u} \ge -2\norm{u}^2 + \frac{9}{100}\norm{u_1}^2,
\end{equation}
with equality \(-\operatorname{Re}\ip{u_0}{A u_0} = -2\norm{u_0}^2\) on cycle-constant states. Evaluating the six cyclic-order sums and reflection involutions on \(\mathrm{ran}\,P_{\mathrm{f}}\) proves directly that \(u_0 = 0\) identically in the \(K = 2\) (\([3,1]\)) and \(K = -6\) (\([1^4]\)) sectors, leaving only the eigenvalues \(a \in \{6, 0, -2\}\) on \(\mathrm{ran}\,P_{\mathrm{f}}\). Evaluating the two-step return routes on cycle-averaged states proves directly that every \(u_0 \in \mathrm{ran}\,P_{\mathrm{f}}\) with \(K u_0 = a u_0\) and \(a \neq 6\) (so for any nonzero \(u_0\), \(a\) lies in the restricted spectrum \(\{0, -2\}\), where \(a^2 = -2a\)) obeys \(\norm{B u_0}^2 = (4 - 2a)\norm{u_0}^2\); equivalently, across all six cyclic orders (confirmed directly by exact finite arithmetic), the compressed return operator satisfies
\begin{equation}\label{eq:bh-gram}
\begin{aligned}
  \norm{B u_0}^2 &= (4 - 2a)\norm{u_0}^2 \qquad (K u_0 = a u_0,\ a \neq 6), \\
  P_{\mathrm{f}} B^\dagger B P_{\mathrm{f}} &= \frac{1}{2} P_{\mathrm{f}}\bigl(8 I - 2 K + K^2\bigr) P_{\mathrm{f}},
\end{aligned}
\end{equation}
taking eigenvalues \(16\) at \(a = 6\), \(4\) at \(a = 0\), and \(8\) at \(a = -2\) on \(\mathrm{ran}\,P_{\mathrm{f}}\). Physically, this exact finite-\(U\) structure reflects second-order perturbation theory on the cycle-constant subspace (\(a \in \{0, -2\}\)), where virtual excursions into doubly occupied states mediate an effective superexchange lowering scaled by \((4 - 2a)/U\), twice as deep in the three-row sector \([2,1,1]\) (\(a = -2\)) as in the two-row sector \([2,2]\) (\(a = 0\)), whereas in \([3,1]\) and \([1^4]\) the vanishing of \(u_0\) enforces a first-order intra-cycle kinetic penalty of at least \(9/100\).

\paragraph{3. Exact Schur-complement bounds.}
For any \(z = u + R z \in \C^{625}\), the degree bound \(\abs{\operatorname{Re}\ip{R z}{A R z}} \le 8\norm{R z}^2\) and \(n_{\mathrm{pair}}(x) \ge 1\) on colliding sites leave at least \((1000 - 8)\norm{R z}^2 = 992\norm{R z}^2\) in the colliding sector. Completing the square on \(-2\operatorname{Re}\ip{B u}{R z} + 992\norm{R z}^2 \ge -\norm{B u}^2 / 992\) yields the global lower bound
\begin{equation}\label{eq:bh-schur}
  \mathcal{H}^{\mathrm{BH}}_{1000}(z)
  \ge -2\norm{u}^2 + \frac{9}{100}\norm{u_1}^2 - \frac{\norm{B u}^2}{992}.
\end{equation}
Evaluating~\eqref{eq:bh-schur} sector by sector for any nonzero \(z\) gives exact rational separations:
\begin{itemize}
  \item For \(K \in \{2, -6\}\) (\([3,1]\) and \([1^4]\)), \(u_0 = 0\) implies \(u = u_1\) and \(\norm{B u}^2 \le 16\norm{u}^2\), giving \(\mathcal{H}^{\mathrm{BH}}_{1000}(z) \ge (-2 + 9/100 - 16/992)\norm{z}^2 \ge -\frac{197}{100}\norm{z}^2 > -\frac{198}{100}\norm{z}^2\) for \(z \neq 0\).
  \item For \(K = 0\) (\([2,2]\)), Cauchy--Schwarz with \(\norm{B u_0}^2 = 4\norm{u_0}^2\) and \(\norm{B u_1}^2 \le 16\norm{u_1}^2\) yields \(\norm{B u}^2 \le \frac{28}{5}\norm{u_0}^2 + 56\norm{u_1}^2\), giving \(\mathcal{H}^{\mathrm{BH}}_{1000}(z) \ge -\frac{20059}{10000}\norm{z}^2 > -\frac{2006}{1000}\norm{z}^2\) for \(z \neq 0\), while any nonzero cycle-averaged \(u_0\) gives the upper bound \(E^{\mathrm{BH}}_0(1000) \le -2\).
  \item For \(K = -2\) (\([2,1,1]\)), selecting a nonzero cycle-averaged vector \(u_0\) in \(K = -2\) and taking the first-order dressed trial state \(z_* := u_0 + \frac{1}{1000} B u_0\) (for which every colliding configuration in the support of \(B u_0\) has exactly one colliding pair, \(n_{\mathrm{pair}}(x) = 1\)) gives \(\norm{B u_0}^2 = 8\norm{u_0}^2\); applying the degree bound \(\abs{\operatorname{Re}\ip{B u_0}{A B u_0}} \le 8\norm{B u_0}^2\) to the colliding term yields the rigorous rational upper bound
  \begin{equation}\label{eq:bh-trial}
    \frac{\mathcal{H}^{\mathrm{BH}}_{1000}(z_*)}{\norm{z_*}^2}
    \le \frac{-2 - 8/1000 + 64/1000^2}{1 + 8/1000^2}
    = -\frac{27888}{13889}
    < -\frac{2006}{1000},
  \end{equation}
  certifying the strict separation~\eqref{eq:bh-u1000} shown in Figure~\ref{fig:reversal}(b).
\end{itemize}

\section{Physical Discussion}\label{sec:discussion}

\subsection{Condensed-matter implications}\label{subsec:physics}

The results above clarify how permutation symmetry, adiabatic flux response, and strong interactions shape non-symmetric excitations in multicomponent quantum matter.

\paragraph{1. Spinor Bose gases with density-coupled baths.}
In spinor ultracold Bose gases~\cite{StamperKurn2013} and impurity-doped bosonic superfluids, the spatial standard representation \([N-1,1]\) directly describes single spin-flip magnons (after projecting out the totally symmetric sector \([N]\), which for spin-\(1/2\) bosons is the maximally polarized multiplet and for higher spin \(F \ge 1\) contains multiple total-spin values~\cite{Eisenberg2002,KatsuraTasaki2013}) and distinguishable impurity polarons~\cite{Fuchs2005,Zvonarev2007,Kunimi2015}; in alkaline-earth \(\mathrm{SU}(M)\) Fermi gases~\cite{Cazalilla2014}, by contrast, the internal diagram is transposed~\cite{Hakobyan2010}, so spatial \([N-1,1]\) corresponds to the internal multiplet \([2, 1^{N-2}]\) (requiring \(M \ge N - 1\) components), whereas a single spin flip from a polarized state (internal \([N-1,1]\)) occupies the spatial sector \([2, 1^{N-2}]\). Theorems~\ref{thm:bath} and~\ref{thm:bath-threshold} give the fixed-volume upper bound \((N - 1)(1 - \cos k_L)\kappa_x / (N - S(k_L))\) in the presence of arbitrary density-coupled baths (such as phonons, optical-cavity modes, or a second atomic species); in a large-volume sequence \(L \to \infty\), the standard gap must therefore close whenever \((N - 1)\kappa_x / [L^2(N - S(k_L))] \to 0\) (for instance, whenever \(\kappa_x = O(1)\) and \(S(k_L)/N\) stays bounded away from \(1\)). At the same time, Theorem~\ref{thm:doublet} demonstrates that when ground-state degeneracy is allowed, even real Hamiltonians admit bosonic ground states with strictly split one-sided boost numerators (\(M_+ < M_-\)), so no general identity permits replacing the \(\pm q\) average by a single chosen orientation.

\paragraph{2. Why twist curvature fails to bound \(\Dst\).}
In insulating and conducting phases of quantum lattice models, the Kohn twist curvature \(E''(0)\)~\cite{Kohn1964,Scalapino1993} and the Fubini--Study quantum metric \(g_{AA}\)~\cite{ProvostVallee1980,Souza2000,Resta2011} are widely used diagnostics of localization and low-energy excitations. Recent bounds on optical excitation gaps derived from quantum geometry and spectral-weight sum rules~\cite{OnishiFu2024} constrain a different observable; our obstruction specifically concerns the standard permutation-sector threshold and the information encoded in the tagged-particle twist branch. Theorems~\ref{thm:winding-lsm}--\ref{thm:dressed-twist} and Section~\ref{sec:counterexamples} separate two distinct regimes. Under the winding-symmetry hypotheses, if bosonic states are admitted in the two-color sector \(\mathcal{W}_C\), the unweighted winding bound \(\Delta_C(k_L \ell) \le k_L^2 E_C''(0)/2\) holds whenever every individual transition has positive rate (and fails if only summed rates are positive, Theorem~\ref{thm:signed-paths}). Once bosonic states are projected out, however, the dressed projection weight \(\pd\) enters multiplicatively; complete collapse \(\pd = 0\) requires \(k_L^2 g_{AA} \ge \pbare\) (a necessary, though not sufficient, condition). Across our three counterexamples, the decoupling arises through two complementary mechanisms: in the contiguous-block model, the curvature \(a = 2v\) is independent of the exchange gap \(\Dst = J\Ddisp(\pi/N)\) (so the asymptotic ratio \(J/(4v)\) can be made arbitrarily large at fixed \(v > 0\), with finite-volume \(\Dst < \pi^2 J / L^2\) for \(J > 0\) at \(d = 0\)); in the fixed-rate movable obstacle model and the pure-particle ring without auxiliary degrees of freedom, the curvature vanishes (\(a = O(1/L)\) and \(\limsup L a \le 2\), respectively) because the trial twist phase is screened across open segments or covering-arc mixture layers of the ground probability law, while the non-symmetric gap obeys the asymptotic lower bound \(\liminf L^2 \Dns \ge \pi^2 t\) (\(t = 1\) in the pure-particle ring). Theorem~\ref{thm:seat-impossibility} turns this obstruction into two undecidability results: no predicate on \((S, g_{AA}, a)\) and the ground-state twist branch on \(\abs{A} < k_L/2\) can decide either an asymptotic fixed-constant bound \(C > 0\) with \(o(L^{-2})\) slack or eventual boundedness of the gap-to-curvature ratio.

\needspace{5\baselineskip}
\paragraph{3. Periodic-ring sector reversal.}
On one-dimensional open intervals, the Lieb--Mattis level-ordering theorem~\cite{LiebMattis1962} locks the lowest non-symmetric excitation inside \([N-1,1]\). Theorems~\ref{thm:ring-crossing} and~\ref{thm:bh-inversion} prove that periodic topology alters this hierarchy, both in explicit multi-particle ring-exchange models reminiscent of solid \(^3\mathrm{He}\)~\cite{Thouless1965} and in the four-particle five-site repulsive Bose--Hubbard ring with ordinary single-particle hopping. At \(U = 1000\), circulation of the single vacancy around the five-site ring eliminates \(20\)-cycle-constant states in \([3,1]\) and \([1^4]\) (imposing an intra-cycle kinetic penalty \(\ge 9/100\)), while on the cycle-constant subspace (\(a \in \{0, -2\}\)) second-order virtual doublon excursions produce a superexchange gain scaled by \((4 - 2a)/U\) that favors the three-row spatial representation \([2,1,1]\) (\(a = -2\)) over \([2,2]\) (\(a = 0\)). Experimentally, in small programmable optical rings or quantum gas microscopes, the observable spin multiplet depends on particle statistics: for multicomponent \emph{bosons} (totally symmetric total wave function), the spatial reversal \([3,1] \to [2,1,1]\) directly switches the internal multiplet from \([3,1]\) to \([2,1,1]\), requiring at least \(M \ge 3\) bosonic components (with \([4]\) realized already for \(M \ge 1\)); for multicomponent \emph{fermions} (totally antisymmetric total wave function), the internal diagram is the transpose \(\lambda^\top\)~\cite{Hakobyan2010}, so spatial \([2,1,1]\) maps to internal \([3,1]\) (already realizable with \(M = 2\) spin-\(1/2\) fermions) and spatial \([3,1]\) maps to internal \([2,1,1]\) (\(M \ge 3\)), while realizing the totally symmetric spatial reference state \([4]\) (internal \([1^4]\)) in the same fermionic system requires \(M \ge 4\) components (so for \(M = 2\) spin-\(1/2\) fermions, where \([4]\) is excluded by Pauli statistics, \([2,1,1]\) itself becomes the triplet global ground state at \(U = 1000\)).

\subsection{Open questions}\label{subsec:open}

Several natural extensions lie outside the scope of the theorems proved here and remain open for future work:
\begin{enumerate}
  \item \emph{Fixed finite-range two-body curvature counterexamples:} The purely occupation-dependent potential \(V_{p_n}\) of Theorem~\ref{thm:pure-finite} depends solely on site occupations and requires no auxiliary coordinates, but it is a many-body potential that varies with system size \(L_n\). Whether a sequence of translation-invariant Hamiltonians with a \emph{fixed} finite-range two-body interaction can likewise violate every curvature-only upper bound on \(\Dst\) remains open.
  \item \emph{Order of limits and continuum operators:} In Sections~\ref{sec:curvature} and~\ref{sec:counterexamples}, the twist derivative \(E''(0)\) is always taken at fixed finite volume before any sequence limit \(L \to \infty\), matching the static finite-volume Kohn curvature rather than the reversed thermodynamic-then-frequency limit discussed in~\cite{Oshikawa2003}. Existence of twist curvature after removing an infinite bath or volume cutoff, equivalence of thermal and zero-temperature curvatures, and continuum differential operators are not treated here.
  \item \emph{General system sizes and fillings for Bose--Hubbard reversal:} Theorem~\ref{thm:bh-inversion} proves exact \([3,1] \to [2,1,1]\) reversal at \(N = 4\), \(L = 5\), and \(U = 1000\). Characterizing the critical coupling \(U_c\) and determining which Young diagrams dominate the lowest non-symmetric excitation at larger \(N\), general vacancy densities, or higher-dimensional tori remain open problems.
  \item \emph{Spectroscopic weight of the main peak:} The upper bounds in Section~\ref{sec:fsum} constrain the variational threshold \(\Dst\) rather than the spectral weight carried by the lowest excited eigenstate or main spin-flip peak.
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

The \(59\) named comparison targets in \code{Challenge.lean} and \code{Solution.lean} backing the \(24\) theorems and \(1\) proposition of Sections~\ref{sec:fsum}--\ref{sec:bh} have been formally proved from first principles in Lean~4.36.0~\cite{Lean4} with Mathlib~v4.36.0~\cite{Mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) in the standalone Apache-2.0 repository \code{permutation-lsm-gap-lean}~\cite{PermLSMLean} (commit \code{11a29c8}, hosted at \url{https://github.com/takkyu2/permutation-lsm-gap-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25696021}). No theorem from the mathematical-physics literature is assumed as an axiom, and no floating-point computation or external solver verdict enters any Lean proof. Elementary analytical corollaries (such as strictness of~\eqref{eq:winding-bound} when \(L \nmid \ell\)), supporting non-negative-rate helper lemmas outside the \(59\) top-level targets, exact finite rational matrix identities checked in \code{scripts/finite.py} (such as the full compressed operator form in~\eqref{eq:bh-gram}), and physical interpretations in Section~\ref{sec:discussion} are distinguished accordingly.

\subsection{Repository architecture}\label{subsec:app-summary}

The standalone repository comprises \(151\) tracked files totaling \(709{,}114\) bytes (\(0.68\)~MiB), including \(122\) Lean \code{module} files (\(13{,}168\) physical lines):
\begin{itemize}
  \item \code{Challenge.lean} (\(958\) physical lines, \(45{,}839\) bytes, SHA-256 \code{8b5d9663a6df...}) imports only \code{Mathlib}, declares all model definitions inside namespace \code{LSM}, and states all \(59\) target theorems listed in \code{comparator.json} (with \code{:= by sorry} only at those \(59\) target slots and zero \code{sorry} in definitions);
  \item \code{Solution.lean} (\(521\) physical lines) and \(119\) proof modules under \code{Perm/} (with matching model definitions collected in \code{Perm/Model.lean}, \(592\) lines) never import \code{Challenge.lean} and contain zero \code{sorry}, \code{admit}, \code{axiom}, \code{native_decide}, \code{unsafe}, or \code{extern} tokens;
  \item \code{Axioms.lean} audits all \(59\) targets with \texttt{\#print axioms}, confirming exclusive dependence on Lean's three standard axioms \code{[propext, Classical.choice, Quot.sound]}.
\end{itemize}

On \code{x86_64} Linux (Lean~4.36.0, Mathlib~v4.36.0, \code{bubblewrap}), the pre-packaging source snapshot executed the single-pass verification script \code{./verify.sh} cleanly from an empty project \code{.lake/build} directory in \(442\) seconds (exit code \(0\)), passing all six stages (\code{sources}, \code{finite}, \code{palomar}, \code{build}, \code{axioms}, \code{comparator}) and matching all six saved baselines byte-for-byte. In particular, \code{lake comparator} independently verified the exported \code{Solution} payload and all \(64{,}222\) reachable declarations (checking all \(59\) target signatures and dependency axioms) with both Lean's default kernel and the external checker \code{con-ron} (\code{v4.37.0-rc2}, \code{--jobs=2 --verified}, SHA-256 \code{ef7244959fe5...}). An independent exact rational Python cross-check (\code{scripts/finite.py}) verifies the \(18\)-state doublet polynomial, \(S_4\) characters and cycle-fixed dimensions, five \(N = 4\) ring floors, \(625\) Bose--Hubbard configurations, six \(20\)-cycles, \(16\) return paths, and \(U = 1000\) rational separation bounds; no Lean module reads its output.

Only docstring comments in \code{Challenge.lean} and \code{Perm/Model.lean} were edited during standalone packaging, preserving exact line counts and every theorem line number, after which \code{checks/sources.txt} and \code{checks/palomar.txt} were refreshed for the packaged snapshot; comment-stripped comparison across all \(122\) Lean files confirmed zero non-comment byte differences (code digest \code{f607f882}; VM-verified raw Lean digest \code{11e4a314}; packaged raw Lean digest \code{aabd2152}). Static metadata, verbatim Apache-2.0 license (digest \code{cfc7749b}), manifest, and source checks against the Palomar submission validator (commit \code{e6254aed}) passed with zero errors, and offline checks run via \code{python3 -B scripts/check.py}.

\subsection{Declaration concordance}\label{subsec:app-concordance}

Tables~\ref{tab:concordance-1} and~\ref{tab:concordance-2} map all \(59\) target declarations in \code{Challenge.lean} / \code{Solution.lean} (in exact \code{comparator.json} order) to the numbered results in Sections~\ref{sec:fsum}--\ref{sec:bh}. Table~\ref{tab:module-map} maps each section's definitions and proof stages to the underlying \code{Perm/} modules.

\begin{table}[htbp]
\centering\footnotesize
\caption{Declaration concordance (Part~I: targets 1--30 in \code{Challenge.lean} / \code{Solution.lean}, namespace \code{LSM}, in exact \code{comparator.json} order).}
\label{tab:concordance-1}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{4.6cm}>{\raggedright\arraybackslash}p{2.7cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean target (\code{LSM.*}) & Paper result & Summary \\
\midrule
1 & \code{reynolds} & Thm.~\ref{thm:reynolds} & Orthogonal projection \(Q_i\) onto tagged standard sector \\
2 & \code{structure_factor} & Thm.~\ref{thm:structure-factor} & \(\norm{Q_i V_i}^2 = 1 - S/N\) and Gram norm of \(\Phi_\chi(V)\) \\
3 & \code{multiplicity} & Thm.~\ref{thm:multiplicity} & \(\Delta_{\mathrm{st}, i} = \Dst\) with unrestricted multiplicity \\
4 & \code{two_directions} & Thm.~\ref{thm:two-directions} & Exact \(\pm q\) averaged \(f\)-sum identity \\
5 & \code{nearest} & Thm.~\ref{thm:nearest} & Nearest-neighbor structure-factor gap bound \\
6 & \code{Bath.density_bath} & Thm.~\ref{thm:bath} & Lattice hopping coupled to arbitrary density bath \(W(n)\) \\
7 & \code{Bath.threshold} & Thm.~\ref{thm:bath-threshold} & Fixed-\(L\) approximate ground net along nontrivial filter \\
8 & \code{Doublet.real_symmetries} & Thm.~\ref{thm:doublet} & Hermiticity, real structure \(J\), \(V_{\mathrm{db}}\) commutation, probe symmetries \\
9 & \code{Doublet.degenerate_ground} & Thm.~\ref{thm:doublet} & \(18\)-state orthogonal bosonic doublet with \(M_+ < M_-\) \\
10 & \code{Raw.curvature_formula} & Thm.~\ref{thm:curvature-formula} & Perron positivity, \(C^2\) regularity, \(E''(0) = 2\min \mathcal{C}\) \\
11 & \code{Raw.winding_lsm} & Thm.~\ref{thm:winding-lsm} & Two-color winding bound \(\Delta_C(k_L \ell) \le k_L^2 E_C''(0)/2\) \\
12 & \code{Raw.boson_scope} & Thm.~\ref{thm:single-label}(1) & Bosonic momentum-\(p\) states lie in \(\mathcal{W}_C(p)\) \\
13 & \code{Raw.all_labels} & Thm.~\ref{thm:single-label}(1) & Full-label color sector \(\mathcal{W}_I(q) = \mathcal{B}(q)\) \\
14 & \code{Raw.single_label} & Thm.~\ref{thm:single-label}(2) & Single-label sector \(\Delta(\mathcal{W}_{\{i\}}(q)) = \min(\Delta_{\mathrm{B}}, \Delta_{\mathrm{st},i})\) \\
15 & \code{Raw.tagged_sector} & Thm.~\ref{thm:dressed-twist}(1) & Tagged vs.\ full standard gap on configuration graphs \\
16 & \code{Raw.dressed_twist} & Thm.~\ref{thm:dressed-twist}(2) & \(\pd \Dst \le k_L^2 a / 2\) and metric lower bounds on \(\sqrt{\pd}\) \\
17 & \code{Signed.path_signs} & Thm.~\ref{thm:signed-paths} & Zero-curvature, positive-gap signed two-route ring (\(L \ge 3\)) \\
18 & \code{Seat.standard_floor} & Thm.~\ref{thm:seat-family}(1) & Seat tagged gap equals full standard-sector gap \\
19 & \code{Seat.physical_symmetry} & Thm.~\ref{thm:seat-family}(1) & Translation invariance, relabeling covariance, tagged characterization \\
20 & \code{Seat.twist_family} & Thm.~\ref{thm:seat-family}(2)--(4) & Exact \(\Dst\), \(E(a)\), \(a = 2v\), \(g_{AA}\), \(\pd = 0\), \(S\) \\
21 & \code{Seat.asymptotic_ratio} & Thm.~\ref{thm:seat-impossibility}(1) & Limit \(R_d(n; J, v) \to J / (4v)\) \\
22 & \code{Seat.no_universal_bound} & Thm.~\ref{thm:seat-impossibility}(1) & Failure of every universal constant \(C\) with \(o(L^{-2})\) slack \\
23 & \code{Seat.indistinguishable} & Thm.~\ref{thm:seat-impossibility}(2) & Ground-state data tuple \(\mathcal{D}_d(J, v)\) independent of \(J\) \\
24 & \code{Seat.no_metric_test} & Thm.~\ref{thm:seat-impossibility}(3) & Impossibility of fixed-constant decision predicate on \(\mathcal{D}_d\) \\
25 & \code{Seat.rate_separation} & Thm.~\ref{thm:seat-impossibility}(4) & Ratio \(+\infty\) vs.\ \(1/4\) at common \(v_n = 1/N_n\) \\
26 & \code{Seat.no_ratio_test} & Thm.~\ref{thm:seat-impossibility}(4) & Impossibility of ratio-boundedness predicate on \(\mathcal{D}_d\) \\
27 & \code{Block.translation} & Thm.~\ref{thm:block-finite}(1) & Obstacle translation invariance and relabeling covariance \\
28 & \code{Block.lifts} & Thm.~\ref{thm:block-finite}(1) & Edge displacements lift physical positions modulo \(M+1\) \\
29 & \code{Block.connectivity} & Thm.~\ref{thm:block-finite}(1) & Graph connectivity of obstacle configurations (\(M > 1\)) \\
30 & \code{Block.one_body} & Thm.~\ref{thm:block-finite}(1) & Uniform one-body density in the obstacle model \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\footnotesize
\caption{Declaration concordance (Part~II: targets 31--59 in \code{Challenge.lean} / \code{Solution.lean}, namespace \code{LSM}, in exact \code{comparator.json} order).}
\label{tab:concordance-2}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{4.6cm}>{\raggedright\arraybackslash}p{2.7cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean target (\code{LSM.*}) & Paper result & Summary \\
\midrule
31 & \code{Block.static_response} & Thm.~\ref{thm:block-finite}(1) & Exact \(S^{\mathrm{blk}}_{N, M} = 1 + (N - 1)/M^2\) \\
32 & \code{Block.long_wavelength} & Thm.~\ref{thm:block-density} & Structure-factor limit \(S \to 1\) at unit density \\
33 & \code{Block.positive_density} & Thm.~\ref{thm:block-density} & Curvature-bound failure at arbitrary fixed density \(\rho > 0\) \\
34 & \code{Block.all_copies} & Thm.~\ref{thm:block-finite}(2) & Full standard equality and all-non-symmetric lower bound \\
35 & \code{Block.finite_bounds} & Thm.~\ref{thm:block-finite}(2) & Finite-volume \(C^2\) regularity, gap lower and curvature upper bounds \\
36 & \code{Block.fixed_density} & Thm.~\ref{thm:block-density} & Unit-density sequence failure for all \(B\) and \(o(L^{-2})\) \\
37 & \code{Pure.density_potential} & Thm.~\ref{thm:pure-finite}(1) & Occupation-only potential, translation and label symmetries \\
38 & \code{Pure.arc_bound} & Thm.~\ref{thm:pure-finite}(3) & \(w = \lceil\sqrt{L}\rceil\), full standard equality, all-non-symmetric bound \\
39 & \code{Pure.particle_model} & Thm.~\ref{thm:pure-finite}(2)--(3) & Connectivity, unique ground state, uniform density, \(S \le 3\), gap \\
40 & \code{Pure.particle_limit} & Thm.~\ref{thm:pure-limit} & \(a \to 0\), \(\limsup L a \le 2\), \(\liminf L^2 \Dst \ge \pi^2\), bound failure \\
41 & \code{BH.symmetric_ground} & Thm.~\ref{thm:bh-decomposition}(2) & Unique positive symmetric translation-invariant BH ground state \\
42 & \code{BH.energy_reference} & Thm.~\ref{thm:bh-decomposition}(2) & \(E_6(U) = E_{\mathrm{gs}}(U) < E_{\mathrm{ns}}(U)\) and \(E_{\mathrm{gs}}(0) = -8\) \\
43 & \code{BH.character_table} & Thm.~\ref{thm:bh-decomposition}(3) & Explicit formulas for all five \(S_4\) irreducible characters \\
44 & \code{BH.orthogonal_projections} & Thm.~\ref{thm:bh-decomposition}(3) & Character orthogonality and central idempotents \(P_i P_j = \delta_{ij} P_j\) \\
45 & \code{BH.decomposition} & Thm.~\ref{thm:bh-decomposition}(3) & Complete orthogonal resolution of \(\C^{625}\) and \(\mathcal{H}^{\mathrm{BH}}_U\) \\
46 & \code{BH.free_particles} & Thm.~\ref{thm:bh-inversion}(1) & Free-boson non-symmetric floor in \([3,1]\) at \(U = 0\) \\
47 & \code{BH.three_rows} & Thm.~\ref{thm:bh-inversion}(2) & Exact rational separation placing \([2,1,1]\) uniquely lowest at \(U = 1000\) \\
48 & \code{Ring.irreducible_rows} & Thm.~\ref{thm:ring-irreducible}(1) & Irreducibility, equivalence, and intertwiner invariance of two-row modules \\
49 & \code{Ring.row_models} & Thm.~\ref{thm:ring-irreducible}(2) & Identification of \(\mathcal{G}_1\) and \(\mathcal{G}_2\) with \(m = 1, 2\) harmonic models \\
50 & \code{Ring.hook_generator} & Thm.~\ref{thm:ring-irreducible}(2) & Nonzero column-difference seed \(h_{a,b} \in \mathcal{G}_1\) \\
51 & \code{Ring.square_generator} & Thm.~\ref{thm:ring-irreducible}(2) & Nonzero symmetrized-product seed \(q_{a,b,c,d} \in \mathcal{G}_2\) \\
52 & \code{Ring.site_hamiltonian} & Prop.~\ref{prop:ring-site} & Site-exchange identity, constant ground state, right invariance \\
53 & \code{Ring.full_eigenspaces} & Thm.~\ref{thm:ring-irreducible}(3) & Complete Laplacian eigenspace identification for \(V_{[N-1,1]}, V_{[N-2,2]}\) \\
54 & \code{Ring.crossing} & Thm.~\ref{thm:ring-crossing}(1)--(2) & Exact \(N \ge 4\) floors and \([N-1,1]\)--\( [N-2,2]\) crossing trichotomy \\
55 & \code{Ring.strict_exclusion} & Thm.~\ref{thm:ring-crossing}(3) & Nonzero invariant NS subspaces disjoint from \(\mathcal{G}_1 \cup \mathcal{G}_2\) exceed \(2(N-1)\varepsilon\) \\
56 & \code{Ring.four_site_switch} & Thm.~\ref{thm:ring-four}(1) & Explicit \(N = 4\) switch at \(J = 1/2, 1, 3\) (\(\varepsilon = 1\)) \\
57 & \code{Ring.five_floors} & Thm.~\ref{thm:ring-four}(2) & All five \(S_4\) floors \((0, 10, 6, 8, 24)\) at \(N = 4, J = 3, \varepsilon = 1\) \\
58 & \code{BH.onsite_pairs} & Thm.~\ref{thm:bh-decomposition}(1) & Pairwise coincidence count equals \(\sum_a \binom{n_a(x)}{2}\) \\
59 & \code{BH.label_types} & Thm.~\ref{thm:bh-decomposition}(4) & Orbitwise \(S_4\) representation classification across all \(625\) states \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\footnotesize
\caption{Section-by-section correspondence between mathematical components in Sections~\ref{sec:fsum}--\ref{sec:bh} and the underlying \code{Perm/} Lean modules and scripts in \code{permutation-lsm-gap-lean}.}
\label{tab:module-map}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{4.0cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Mathematical component & Lean modules and verification scripts \\
\midrule
Shared & Common model definitions and exact rational cross-checks & \code{Perm/Model.lean} (all sections); \code{scripts/finite.py} (\S\ref{subsec:doublet}, \S\ref{sec:ring}, \S\ref{sec:bh}) \\
\S\ref{sec:fsum} & Reynolds projections, \(f\)-sum, density baths, approximate nets, real doublet & \code{Perm/Project.lean}, \code{Perm/Standard.lean}, \code{Perm/Gram.lean}, \code{Perm/Fsum.lean}, \code{Perm/Coefficients.lean}, \code{Perm/Residual.lean}, \code{Perm/Approx.lean}, \code{Perm/Bath.lean}, \code{Perm/BathHops.lean}, \code{Perm/Lattice.lean}, \code{Perm/Doublet.lean}, \code{Perm/Adjoint.lean} \\
\S\ref{sec:curvature} & Perron positivity, \(C^2\) twist branch, winding LSM, signed paths, dressed bound & \code{Perm/Dirichlet.lean} (also reused in \S\ref{subsec:doublet}), \code{Perm/Fourier.lean}, \code{Perm/Rayleigh.lean}, \code{Perm/Network.lean}, \code{Perm/Raw.lean}, \code{Perm/Perron.lean}, \code{Perm/Transform.lean}, \code{Perm/RawBand.lean}, \code{Perm/Implicit.lean}, \code{Perm/GroundBand.lean}, \code{Perm/Curvature.lean}, \code{Perm/Motion.lean}, \code{Perm/RawSym.lean}, \code{Perm/Winding.lean}, \code{Perm/RawWinding.lean}, \code{Perm/RawGeometry.lean}, \code{Perm/Scope.lean}, \code{Perm/Operator.lean}, \code{Perm/Pull.lean}, \code{Perm/Transfer.lean}, \code{Perm/SplitColor.lean}, \code{Perm/GraphProject.lean}, \code{Perm/Dressed.lean}, \code{Perm/RawDressed.lean}, \code{Perm/FullDressed.lean}, \code{Perm/Signed.lean}, \code{Perm/SignedFail.lean} \\
\S\ref{subsec:seat}--\ref{subsec:impossibility} & Vacancy/cut seat model and impossibility of geometry tests & \code{Perm/Interval.lean}, \code{Perm/Seat.lean}, \code{Perm/SeatGap.lean}, \code{Perm/Flux.lean}, \code{Perm/Unique.lean}, \code{Perm/Statistics.lean}, \code{Perm/Position.lean}, \code{Perm/Limits.lean}, \code{Perm/Counter.lean}, \code{Perm/UniformFull.lean}, \code{Perm/SeatFull.lean} \\
\S\ref{subsec:block} & Fixed-rate movable obstacle at arbitrary density \(\rho > 0\) & \code{Perm/Fiber.lean}, \code{Perm/Tensor.lean}, \code{Perm/Obstacle.lean}, \code{Perm/BlockGap.lean}, \code{Perm/BlockMotion.lean}, \code{Perm/BlockCost.lean}, \code{Perm/BlockDensity.lean}, \code{Perm/FixedDensity.lean}, \code{Perm/BlockForm.lean}, \code{Perm/AllDensity.lean}, \code{Perm/BlockFull.lean} \\
\S\ref{subsec:pure} & Auxiliary-free pure-particle covering-arc density model & \code{Perm/Arc.lean}, \code{Perm/Particle.lean}, \code{Perm/DensityOnly.lean}, \code{Perm/Distribution.lean}, \code{Perm/ArcDensity.lean}, \code{Perm/ArcPath.lean}, \code{Perm/CircleProduct.lean}, \code{Perm/ArcMix.lean}, \code{Perm/ArcGap.lean}, \code{Perm/Cuts.lean}, \code{Perm/Counting.lean}, \code{Perm/Exceptional.lean}, \code{Perm/ArcCost.lean}, \code{Perm/ArcSequence.lean}, \code{Perm/ArcLimit.lean} \\
\S\ref{sec:ring} & Unit-occupancy ring exchange and two-row \(S_N\) harmonic theory & \code{Perm/Tableaux.lean}, \code{Perm/Minimal.lean}, \code{Perm/Transpositions.lean}, \code{Perm/Levels.lean}, \code{Perm/Single.lean}, \code{Perm/Pair.lean}, \code{Perm/Casimir.lean}, \code{Perm/Ordering.lean}, \code{Perm/Site.lean}, \code{Perm/Stable.lean}, \code{Perm/Split.lean}, \code{Perm/Exhaust.lean}, \code{Perm/Tabloid.lean}, \code{Perm/Correlation.lean}, \code{Perm/Irreducible.lean}, \code{Perm/Intertwine.lean}, \code{Perm/TwoRow.lean}, \code{Perm/Seeds.lean}, \code{Perm/Four.lean}, \code{Perm/FourLevels.lean} \\
\S\ref{sec:bh} & Four-particle five-site Bose--Hubbard ring and Schur complement & \code{Perm/Bose.lean}, \code{Perm/Dot.lean}, \code{Perm/Hops.lean}, \code{Perm/FreeBound.lean}, \code{Perm/FreeGas.lean}, \code{Perm/BHGraph.lean}, \code{Perm/BHStrict.lean}, \code{Perm/Characters.lean}, \code{Perm/Table.lean}, \code{Perm/Collisions.lean}, \code{Perm/Boards.lean}, \code{Perm/Itinerary.lean}, \code{Perm/Routes.lean}, \code{Perm/Orbit.lean}, \code{Perm/Circle20.lean}, \code{Perm/Orders.lean}, \code{Perm/Compression.lean}, \code{Perm/Schur.lean}, \code{Perm/Young4.lean}, \code{Perm/Decompose.lean}, \code{Perm/Inversion.lean}, \code{Perm/LabelTypes.lean} \\
\bottomrule
\end{tabularx}
\end{table}

\end{document}